\documentclass[11pt,a4paper]{article}
\usepackage[width=166mm,height=244mm,top=25mm,headheight=15pt,
            headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathrsfs}
\input{glyphtounicode}
\usepackage{xcolor,enumitem,needspace,fancyhdr}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\usepackage{titlesec}
\titleformat{\section}{\Large\bfseries\color{accent}}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries\color{accent}}{\thesubsection}{0.7em}{}
\definecolor{accent}{HTML}{163F58}
\definecolor{quiet}{HTML}{455462}
\definecolor{internal}{HTML}{125A69}
\hypersetup{
  pdftitle={Base-change kernels in THH towers for degree-nine covers with dihedral inertia},
  pdfauthor={Rui Hao},
  pdfsubject={Elliptic quotients, vertical divisors and base change in characteristic three},
  pdfkeywords={Cartier operator, de Rham-Witt complex, Picard group, wild ramification, topological Hochschild homology},
  colorlinks=true,linkcolor=internal,citecolor=internal,urlcolor=internal,
  pdfdisplaydoctitle=true}
\fancypagestyle{opening}{%
 \fancyhf{}
 \fancyfoot[R]{\small\thepage}}
\setlist[enumerate]{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=2.1em}
\setlist[itemize]{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.6em}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheoremstyle{main}{9pt plus 2pt}{9pt plus 2pt}{\itshape}{}%
 {\bfseries\color{accent}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{mainthm}{Theorem}

\theoremstyle{plain}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}

\theoremstyle{definition}

\newcommand{\FF}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAf}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\sL}{\mathscr L}

\newcommand{\cK}{\mathcal K}

\newcommand{\cO}{\mathcal O}
\newcommand{\cC}{\mathcal C}

\newcommand{\Rrel}{\mathrm{rel}}

\newcommand{\sep}{\mathrm{sep}}
\newcommand{\ks}{K^{\sep}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\divi}{\operatorname{div}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Br}{\operatorname{Br}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\THH}{\operatorname{THH}}

\newcommand{\dlog}{d\log}

\newcommand{\trans}{\mathsf t}

\newcommand{\proofpart}[1]{\par\medskip\noindent\textit{#1.}\enspace}

\theoremstyle{plain}

\newtheorem{proposition}[prop]{Proposition}

\theoremstyle{definition}

\newcommand{\markv}{\operatorname{mark}_v}
\newcommand{\YY}{\mathcal Y}
\newcommand{\LL}{\mathcal L}
\newcommand{\Q}{\mathbb Q}

\begin{document}

\thispagestyle{opening}
\begin{center}
{\fontsize{18.6}{22}\selectfont\bfseries\color{accent}
Base-change kernels in THH towers for\\
degree-nine covers with dihedral inertia\par}
\vspace{9pt}
{\large Rui Hao\par}
\end{center}
\begin{abstract}
We determine the base-change kernels at every depth in the fixed-point
tower of topological Hochschild homology for a class of degree-nine
covers in characteristic three. The generic projection has arithmetic
and geometric group $\mathrm{PSL}_2(8)$ and dihedral inertia of order
eighteen with lower jumps $1,7$ at both ends. If the space of functions
with poles of order at most three at the two ends has dimension at
least three, the kernel stabilizes at depth one. It is either zero
or cyclic of order three. We give a necessary and sufficient condition
for the second case and construct covers realizing both signs of the
return. Without the dimension condition, we express every level as a
quotient of the torsion in two fixed groups. A character of order
dividing nine and two polynomial coefficients describe the classes
before Frobenius descent. A single test on the open surface detects
their simultaneous vanishing after pullback.
\end{abstract}

\section{Introduction}\label{sec:intro}
A finite \'etale cover can make a class in a fixed-point tower more
divisible. The obstruction at depth $m$ is the kernel after reduction
modulo $3^m$. For the covers considered here this kernel is killed
by nine. Its exponent alone gives little information about the depth
at which the last new class appears. The difficulty is that a divisor
class on the open surface can become a boundary at a later depth.

We study this problem through the Jacobians of the generic curve
and the curve of ordered pairs of distinct sheets. Keeping the
two pullbacks of a divisor on the same surface gives a simultaneous
test at all components of each special fibre. In the presence of
an elliptic quotient, we can evaluate the test and classify the
kernels explicitly.

\paragraph{Hypotheses (D0).}
Let $k=\overline{\FF}_3$, $K=k(u)$, $\Omega=\overline K$ and
$\Gamma=\Gal(\Omega/K)$. Let $C$ be a connected finite \'etale
algebra of rank nine over $A=\FF_3[u,v^{\pm1}]$. Write
$U=\Spec(C\otimes_{\FF_3}k)$ and $X=\Spec k[u,v^{\pm1}]$.
The generic fibre of $U$ over the $u$-line is
$\YY^\circ=\YY-\{P,Q\}$, where $\YY/K$ is smooth, projective and
geometrically integral, $P,Q$ are distinct rational points, and
$\divi(v)=9(P-Q)$. Over both $K(v)$ and $\Omega(v)$ the Galois
closure has group $G=\PSL_2(8)$ in its natural nine-point action.
At both ends inertia is dihedral of order eighteen with lower
wild jumps $1,7$. These are the standing assumptions throughout.
The product $A_\times$ of the leading polar coefficients of
$1/v$ at $P$ and $v$ at $Q$ is unrestricted.

\vfill
{\footnotesize\color{quiet}\noindent\rule{.24\linewidth}{.35pt}\par
\smallskip\noindent\textbf{Rights notice.} No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder's express written consent.\par}
\newpage

\subsection{The tower and the elliptic case}
For a smooth affine $\FF_3$-algebra $D$, take the genuine fixed points
$\THH(D)^{C_{3^{j-1}}}$ for $j\ge1$, with inclusions $F$.
Let $T(D)$ denote the kernel of the Milnor map from $\pi_0$ of their
homotopy limit to $\varprojlim_F W_jD$. Put $T_m(D)=T(D)/3^mT(D)$.
The base-change kernel $\cK_m$ is the kernel of $T_m(A)\to T_m(C)$.
Multiplication by three induces the upward maps, and
$\cK_\infty=\varinjlim_m\cK_m$. Cyclotomic restriction from the next
level defines the return $\rho$ on the tower. The opposite transition
in $m$ is reduction, denoted by $r$.

For a divisor $D$ write $\LL(D)=H^0(\YY,\cO_{\YY}(D))$ and
$l(D)=\dim_K\LL(D)$. Our first result computes every kernel
under a condition on one space of functions.

\begin{mainthm}[Elliptic quotient]\label{thm:elliptic}
Under \textup{(D0)}, the inequality $l(3P+3Q)\ge3$ is equivalent
to the existence of an involution interchanging $P,Q$ with quotient
of genus one. It is also equivalent to the following presentation
of the generic field given by
\begin{equation}\tag{1}\label{eq:1}
 \begin{gathered}
 B:\quad X_0^3-X_0=Y^2,\qquad w=(X_0-Y)^3+Y,\\
 w=t+\mu v+\nu/v,\qquad K(\YY)=K(v,Y),\\
 t\in K,\qquad \mu,\nu\in K^\times,\qquad L=\mu\nu .
 \end{gathered}
\end{equation}
In this case all upward maps are isomorphisms and
\[
 \cK_m\simeq\cK_\infty\simeq 0\quad\text{or}\quad \Z/3
 \qquad(m\ge1).
\]
Every reduction map on the kernels is zero. The nonzero group is
generated by a marked class. The criterion in \eqref{eq:2} below
determines its occurrence and the action of $\rho$. Both signs
occur for covers with $A_\times\in K^{\times9}$.

The path $\lambda$ with odd entries $[u]\,d\log[v]$ and even
entries zero has image of exact order $3^m$ in $T_m(C)$ for
every $m\ge1$.
\end{mainthm}

Let $O$ denote the point at infinity of $B$. The \'etale model
forces $\mu,\nu\in\FF_3[u]$. We impose no polynomial hypothesis
on $t$. At each finite pole of order $p$ of $t$, existence of
the model forces $9\mid p$ and both $\mu,\nu$ to vanish to order
at least $p/2$, as proved in Section~\ref{sec:poles}. The
finite-pole example in Section~\ref{sec:surface} includes a
local verification on the normalization.

\paragraph{The criterion.}
Fix $\zeta\in k$ with $\zeta^2=-1$. For a nonconstant $s\in k[u]$
put
\[
 \begin{aligned}
 L_B(s)&=s^{54}+s^{36}-s^{27}-s^{12}+s^9-s^6+s^3-s,\\
 L_C(s)&=s^{27}-s^{18}+s^9+s^6-s^3-s,\\
 p_B(s)&=s^{28}+s^{13}+s^{11}-s^{10}-s^7-s^4+s^2-s,\\
 p_C(s)&=s^{10}-s^7+s^4-s .
 \end{aligned}
\]
One may subtract the same element of $\FF_3$ from $X_0,w,t$.
Write $[\psi]$ for the class in $k[u]/\{h^3-h:h\in k[u]\}$.
The kernel in Theorem~\ref{thm:elliptic} is nonzero if and only if
$\mu,\nu\in k[u]^3$ individually and, after the allowed translation,
one row holds with $[\psi]\ne0$. The last column is the return
on the resulting line.
\begin{equation}\tag{2}\label{eq:2}
 \begin{array}{c|cccc}
   &t& L& \text{representative of }[\psi]&\epsilon\\ \hline
 \mathrm A&0&s&\zeta s&-1\\
 \mathrm B&-s^{27}-s^9&L_B(s)&p_B(s)&+1\\
 \mathrm C&s^3&L_C(s)&\zeta p_C(s)&-1
 \end{array}
\end{equation}
In rows B and C the indicated class is automatically nonzero.
In row A one must reduce after substituting $s(u)$.
In each row $A_\times$ is a ninth power precisely when $s\in K^9$.
This product condition leaves the two separate cube tests in force.
When $t,L$ are both constant or when $t$ has a finite pole, the
kernel is zero at every depth.

\subsection{All depths without a dimension condition}
On the small \'etale site let $\sL_m=\Gm/(\Gm)^q$ for $q=3^m$.
Let $\tau$ cube the elements of $k$ and fix the original algebra,
and let $\varphi$ be Witt Frobenius. By the Milnor description
and periodic descent in \cite[Theorem~A and \S2]{Hao},
\begin{equation}\tag{3}\label{eq:3}
 \begin{aligned}
 E_m&=\ker\big(H^1(X,\sL_m)\longrightarrow H^1(U,\sL_m)\big),\\
 T(C)&=\varprojlim\nolimits_F^1 W_j\Omega^1_C,\qquad
 T_m(C)=T(C)/3^m T(C),\\
 \cK_m&=\ker\big(T_m(A)\longrightarrow T_m(C)\big)
 \simeq (E_m\otimes_{\Z/q} W_m(k))^{\tau\otimes\varphi}.
 \end{aligned}
\end{equation}
The return is $\rho=1\otimes\varphi^{-1}=\tau\otimes1$.
On $\sL_m$ the upward map is induced by cubing, and reduction
uses the same function at the preceding level. Since $\Pic(X)=0$,
the power sequence embeds the $E_m$ as nested subgroups of
$H^2(X,\Gm)$. Put $E_\infty=\bigcup_m E_m$.
Finite \'etale transfer kills $E_m$ by nine. This also follows
for $\cK_m$ from \eqref{eq:3}.

In the noncube case $A_\times\notin K^3$, \cite[Theorem~A and
Corollary~1.1]{Picard} prove that the three-primary torsion
in $\Pic(U)$ is divisible and all the kernels vanish.
Here we retain the entire Picard contribution without assuming
the noncube condition. Theorem~\ref{thm:bound} embeds the group
of cocycles into a fixed geometric torsion group.
Theorem~\ref{thm:fixed} then describes the image and its subgroup
of boundaries by two groups independent of $m$. Their multiples
by $3^m$ coincide precisely at the depths where the stable kernel
has been reached.

Theorem~\ref{thm:parameter} treats the distinct operation of
replacing $u$ by $z^3$. On the original base every class before
descent has a unique expression
\[
 \markv(\chi)+\big[(a_-(u)/v+a_+(u)v)\,du\big].
\]
Here $\markv(\chi)$ is the marked class formed from an unramified
character of order dividing nine and $v$, as in \cite[Theorem~B]{Hao}.
The polynomials $a_\pm$ and the character must pass one joint
test, \eqref{eq:48}. Parameter change removes the two differential
terms and preserves exact order nine for any class of that order.
A character found on the new base requires a separate test for
descent. Example D exhibits a new class of order three. The
existence of an order-nine class on the original base remains open.

Sections~\ref{sec:elliptic}--\ref{sec:surface} prove
Theorem~\ref{thm:elliptic}. The first step recovers the elliptic
quotient from the linear system. The next steps classify the
Cartier-fixed forms, treat rational parameters with finite poles,
exclude invariant lifts of order nine in the nonconstant case,
and test the surviving classes on the surface.
Section~\ref{sec:general} returns to all covers satisfying
\textup{(D0)}. The final construction recovers periodic paths from
the three coordinates.

\section{Cocycles and geometric torsion}\label{sec:cocycles}

Write $J=\Pic^0_{\YY/K}$, $D_0=[P-Q]$ and
$J'=J/\langle D_0\rangle$, with quotient map $\pi:J\to J'$.
The point $D_0$ has order nine even over $\Omega$, since otherwise
$v$ would be a cube times a constant, contrary to separability.
A unit on $\YY^\circ_\Omega$ has divisor supported at the two
ends, so the units are exactly $\Omega^\times v^\Z$.
Restriction identifies $\Pic(\YY^\circ_\Omega)$ with $J'(\Omega)$.
Let
\[
 M=\big((J(\Omega)/\langle D_0\rangle)[3^\infty]\big)^\Gamma,\qquad
 C_m^1=Z^1(U/X,\sL_m).
\]
Here $C_m^1$ is the group of \v Cech one-cocycles for the given cover
before dividing by boundaries. Write $\chi(H,\alpha)$ for the
characteristic polynomial of $\alpha$ on an $\FF_3$-space $H$.

\begin{mainthm}[Cocycle bound]\label{thm:bound}
Under \textup{(D0)} there are a $\tau$-equivariant injection and an
exact sequence
\begin{equation}\tag{4}\label{eq:4}
 \begin{gathered}
 C_m^1\hookrightarrow M[q],\\
 0\longrightarrow\Pic(U)[q]\longrightarrow C_m^1
    \longrightarrow E_m\longrightarrow0 .
 \end{gathered}
\end{equation}
The upward maps on cocycles are inclusions in $M$. If $3^a M=0$
for $a\ge1$, both $E_m$ and $\cK_m$ stabilize by depth $a$.
In all cases
\begin{equation}\tag{5}\label{eq:5}
 \chi(\cK_\infty[3],\rho)\mid \chi(M[3],\tau).
\end{equation}
\end{mainthm}

\begin{proof}
\proofpart{The ordered sheets}
On a regular integral scheme $S$ in use here, $\sL_m(S)$ consists
of rational functions whose divisor is divisible by $q$, taken
modulo $q$th powers. In fact, local factoriality makes the quotient
divisor Cartier, and dividing the function by $q$th powers of local
equations gives the local units. Conversely the kernel at the
generic point is zero by normality and uniqueness of $q$th roots.
Equivalently this description follows by associating to a section
a line bundle with a trivialization of its $q$th power.

Let $V=(U\times_X U)-\operatorname{diag}U$, with projections
$p_1,p_2$, and let $W$ be the smooth projective model over $K$
of its generic fibre over the $u$-line. The group $G$ acts sharply
triply transitively. Thus the generic loci of two and three
distinct sheets are geometrically integral, and the latter has
function field the normal closure. Write $Z$ for its complete
model. Over the open curve these maps are \'etale. Above the two
rational ends of $\YY$ the Galois map $Z\to\YY$ has degree $56$,
so the residue degrees divide $56$ and are separable. The regular
model is therefore smooth there, and the same holds for $W$, a
quotient by a group of order seven. In particular the end points
remain reduced after extending the field of constants.

The lower ramification groups at each end of $Z$ have orders
$18,9,3,\ldots,3,1$ with six occurrences of $3$. The different
exponent $17+8+6\cdot2=37$ upstairs is $1+2\cdot18$ by the tame
quadratic step over $\YY$ and the different formula \cite[Ch.~IV]{Serre}. Thus
\[
 g(\YY)=10,\qquad \divi(d_{\Rrel}\log v)=9P+9Q .
\]
Here $d_{\Rrel}$ denotes differentiation over the parameter field.
This computation, like the principal-part calculation of
\cite[Lemma~6.1]{Hao}, uses only the ramification assumptions.

\proofpart{The map to $M$}
Represent a cocycle by $F$ on $V$, with value one on the diagonal.
Over $\Omega$ the base of the generic projection is $\Gm$.
It has trivial Picard group and trivial Brauer group, the latter
by injection into the function field and Tsen's theorem \cite{GS}. The power
sequence gives $H^1(\mathbb G_{m,\Omega},\sL_m)=0$. Hence the geometric
cocycle is the boundary $\delta g=p_2^*g/p_1^*g$ of a section on
$\YY^\circ_\Omega$. Map the cocycle to the class of
$\divi(g)/q$ on this open curve. Another choice differs by a
section from the base, necessarily represented by a unit, so the
class is well defined and $\Gamma$-invariant. Cubing $g$ and
replacing $q$ by $3q$ preserves the class.

If the class is zero, $g$ is represented by a unit and therefore
comes from the base. Thus $F$ becomes a $q$th power geometrically.
On $W$ the orders at the open points are divisible by $q$ by the
section condition. At the ends this follows from the separable
residue fields. The divisor $\divi(F)/q$ on $W$ is geometrically
principal. A degree-zero line bundle trivial over $\Omega$ has
a nonzero section already over $K$ by flat base change for $H^0$,
so is trivial. Consequently $F=c h^q$, with $c\in K^\times$ and
$h\in K(W)^\times$. On the all-distinct component the cocycle
condition gives $F_{12}F_{23}/F_{13}\in K(Z)^{\times q}$.
It follows that $c$ is a $q$th power in $K(Z)$ and hence in $K$,
since $Z$ is geometrically integral. This proves injectivity.

\proofpart{Boundaries and stabilization}
The units on $U$ are $k^\times v^\Z$. Indeed a generic unit
is in $K^\times v^\Z$ and its constant factor must have zero
order at every finite point of the line. The kernel of the
boundary map on $\sL_m(U)$ consists of sections descending from
$X$. Since $\Pic(X)=0$, these are precisely the images of the
units. The power sequence now identifies the boundaries with
$\Pic(U)[q]$. Descent of torsors identifies the quotient of
cocycles by boundaries with $E_m$, proving \eqref{eq:4}.

If $3^aM=0$ and $m\ge a$, every cocycle takes values in
$\sL_m[3^a]=\sL_a$, embedded by raising to $3^{m-a}$.
This identity of sheaves follows from injectivity of cubing on
units on the small \'etale site. The unique lower sections on the
diagonal and on $V$ satisfy the cocycle condition by the same
injection on triple intersections. Hence $E_a\to E_m$ is onto,
and it is injective by the Brauer description on $X$.
Equation~\eqref{eq:3} gives the assertion for $\cK_m$.

Finally $M[q]$ is finite, since its elements have representatives
in $J[9q](\Omega)$. For a finite abelian three-group $H$ with
automorphism the kernel and cokernel of multiplication by three
have identical composition factors with multiplicities. Apply
this to $C_m^1$ and $E_m$, and use the surjection modulo three
in \eqref{eq:4}. It follows that
\[
 \chi(E_m[3],\tau)\mid\chi(C_m^1[3],\tau)\mid\chi(M[3],\tau).
\]
The return identification after scalar extension in \eqref{eq:3}
and finite attainment of the direct limit
\cite[Theorem~A]{Hao} give \eqref{eq:5}.
\end{proof}

The quotient by the marking precedes taking $\Gamma$-invariants in
$M$. The group $M[3]$ can be computed from Cartier-fixed forms with
at most simple poles at the two ends, modulo the line generated by
$d_{\Rrel}\log v$, followed by taking invariants. The cocycle
injection alone imposes neither rationality of every geometric
invariant nor surjectivity onto $M[q]$.

\section{The elliptic quotient and the Cartier equations}\label{sec:elliptic}

We first prove the geometric equivalences in
Theorem~\ref{thm:elliptic}. The main issue is to exclude a smooth plane
sextic. We then determine the map from the elliptic quotient to the
line, including its field of definition. This gives a basis in which
the calculation of \(M[3]\) reduces to two additive equations.

\subsection{The linear system at the two ends}

Work over \(\Omega\), which leaves the dimension of the linear
system unchanged by flat base change. Put \(D_+=P+Q\). We use
the different exponent eighteen at each end computed in the proof
of Theorem~\ref{thm:bound}, together with
\[
 g(\YY)=10,\qquad
 \ell=d_{\Rrel}\log v,\qquad \divi(\ell)=9D_+ .
\]

\begin{lemma}\label{lem:ell-linear}
If \(l(3D_+)\ge3\), then either \(\YY\) admits an involution
exchanging \(P,Q\) with quotient of genus one, or \(\YY\) is
a smooth plane sextic with a line cutting out \(3D_+\).
\end{lemma}
\begin{proof}
For any involution \(\iota\) exchanging the two ends,
\(v\,\iota^*v=c\in\Omega^\times\) by the divisor of \(v\). On the
quotient \(w_0=v+c/v\) has a single pole of order nine. The map
\(v\mapsto w_0\) has local degree one at both ends, as does the
quotient map. Hence the different exponent of \(w_0\) at its pole is
eighteen. A separable degree-nine map between rational curves has
total different of degree sixteen, so this quotient cannot be rational.

In fact there is no hyperelliptic map. Its involution would act by
\(-1\) on regular differentials, since invariant differentials descend
to the rational quotient in this tame case. By the divisor of
\(\ell\) it would preserve the pair of ends. Fixing both ends would
give \(2P\sim2Q\), contrary to the order nine of \(D_0\). Exchanging
them has just been excluded for a rational quotient.

Choose three independent sections of \(3D_+\) including \(1\).
After removing the fixed divisor, the degree of the map times the
degree of its nondegenerate plane image is at most six. For a conic
the map must have degree three, by the genus and the exclusion of a
hyperelliptic map. There is then no fixed divisor. The section \(1\)
exhibits \(3D_+\) as the pullback of an effective divisor of degree
two on the conic. A double point would give even multiplicities.
Two distinct points must pull back to \(3P\) and \(3Q\), again
contradicting the order of \(D_0\).

For a cubic image the degree must be two, and the cubic is smooth
since its normalization cannot be rational. Again there is no fixed
divisor. In the pullback \(3D_+\) the odd multiplicities force both
ends to be unramified, so they are exchanged. In all remaining cases
the map is birational. The arithmetic genus
\((d-1)(d-2)/2\) of a plane curve of degree \(d\le6\) is at least ten
only for \(d=6\), with equality. The image is therefore smooth and
the section \(1\) gives the asserted line.
\end{proof}

\subsection{Exclusion of the plane sextic}

\begin{lemma}\label{lem:ell-sextic}
The plane sextic in Lemma~\ref{lem:ell-linear} cannot occur.
\end{lemma}
\begin{proof}
Take the line cutting out \(3D_+\) as the line at infinity and
write \(x,y\) for affine coordinates. Both \(v\) and \(v^{-1}\) have
poles bounded by \(9D_+\). The restriction of plane cubics is
surjective onto this space, by
\(H^1(\PP^2,\cO_{\PP^2}(-3))=0\). Write \(v=f(x,y)\),
\(v^{-1}=g(x,y)\) with degrees at most three. The nonzero polynomial
\(fg-1\) vanishes on the sextic, so it is an equation of the curve
and both degrees are three. The homogenized cubics cut out \(18P\)
and \(18Q\), respectively. Each zero of either leading form on the
line at infinity lies on the sextic by its equation. The two leading
forms therefore become \(x^3,y^3\) after a linear change and scaling.

\proofpart{Reduction to a polynomial in one variable}
The Jacobian determinant of \(f,g\) has no zero on the affine curve.
Indeed \(g\,df+f\,dg\) is a nonzero conormal there. Dependence of
\(df,dg\) would make \(df\) vanish on the tangent line, contrary to
étaleness of \(v\). Since the cubic terms have zero derivative, the
determinant has degree at most two, hence poles of order at most six
at each end. The unit group \(\Omega^\times v^{\Z}\) of the open
curve forces it to be constant, and the degree bound gives the same
identity on the whole plane.

Subtract the constant column of \((f,g)^{\trans}\) and normalize the
linear part to the identity by an invertible change of target. The
Jacobian \(N(x,y)\) of the quadratic part is a linear matrix with
\(\det(1+N)=1\). Comparing degrees gives
\(\Tr N=\det N=0\). If \(N\) vanished identically, both original
quadratic parts would vanish. All first partials of the homogenized
sextic equation would then vanish at infinity. By a simultaneous
change of source and target we can therefore make a nonzero value of
\(N\) the matrix unit \(E_{21}\). Every value \(H\) satisfies
\(\det(H+cE_{21})=0\) for all \(c\), so \(H_{12}=0\).
Trace and determinant zero now force both diagonal entries to vanish.
It follows by differentiation that the quadratic column is
\((0,\lambda x^2)^{\trans}\), with \(\lambda\ne0\).

Thus we have equations
\[
 \begin{pmatrix}a&b\\ d&e\end{pmatrix}
 \begin{pmatrix}x^3\\ y^3\end{pmatrix}
 +\begin{pmatrix}x\\ y+\lambda x^2\end{pmatrix}
 =\begin{pmatrix}A(v)\\ B(v)\end{pmatrix},
\]
where \(ae-bd\ne0\) and the two entries on the right are linear
combinations of \(1,v,v^{-1}\) with independent nonconstant parts.
If \(b=0\), the first equation gives an intermediate field of
degree at most three over \(\Omega(v)\). It is nontrivial, since
\(x\) is nonconstant with poles bounded by \(3D_+\) and hence cannot
belong to \(\Omega(v)\). This contradicts primitivity of the
nine-point action. Solving first for \(y^3\) therefore gives
\[
 y=c_3 x^3-\lambda x^2+c_1 x+C(v),\qquad
 c_3=(ae-bd)/b,\quad c_1=e/b,\quad C=B-eA/b .
\]
Cubing and substituting into the first equation yields
\[
 F(x)=x^9+h x^6+j x^3+k_1x=z(v),\qquad
 z(v)=\frac{A(v)-bC(v)^3}{b c_3^3}.
\]
Here \(h=-\lambda^3/c_3^3\) and \(k_1=1/(b c_3^3)\) are nonzero.
The map \(z(v)\) is separable since \(A'(v)\ne0\). Its poles are
confined to \(0,\infty\), each of order at most three.

\proofpart{The intermediate line}
Let \(L_0\) be the splitting field of \(F(X)-z\) over the independent
rational field \(\Omega(z)\), with group \(H\). Since \(x\) generates
\(\Omega(\YY)\) over \(\Omega(v)\), base change to \(\Omega(v)\)
gives the group \(G=\PSL_2(8)\) inside \(H\). In the compositum,
\(L_0^G=L_0\cap\Omega(v)\), so \(r=[H:G]\) divides \(\deg z(v)\le6\).
The action of \(G\) on the \(r\) cosets is trivial by simplicity and
\(7\nmid r!\). Thus \(G\) is normal in \(H\).

Write a second root as \(x+d_1^3\). Subtracting the equations and
taking a cube root gives
\[
 x=h^{-1/3}d_1^6+d_1^3+(j/h)^{1/3}
                   +(k_1/h)^{1/3}d_1^{-2}.
\]
This recovers \(d_1\) in the field generated by the two roots, by
\(d_1=d_1^3d_1^{-2}\). The map \(d_1\mapsto x\) has ramification
index six at infinity, so \(6\mid |H_x|\) by passage to the Galois
closure over \(\Omega(x)\). As \(|H_x|=56r\), we have \(3\mid r\).
The cover defined by \(F\) and its closure are étale away from
infinity because \(F'=k_1\). If \(r=6\), the normal Sylow
three-subgroup of \(H/G\) would yield a quadratic cover of the line
branched only at infinity, impossible by Riemann--Hurwitz.

Consequently \(r=3\). By Lüroth's theorem
\(L_0^G=\Omega(w_0)\), a cyclic cubic cover of the \(z\)-line
totally ramified at infinity and unramified elsewhere. Put its unique
point over infinity at \(w_0=\infty\). Each pole order of \(z(v)\)
is divisible by three. Both ends must be poles, since at any end
mapping to a finite value the pullback of \(F\) would be étale.
Thus each pole order is three, and \(v\mapsto w_0\) has degree two
and local degree one at both poles.

The field \(\Omega(w_0,x)\) has degree nine over \(\Omega(w_0)\) by
transitivity of \(G\), and index two in \(\Omega(\YY)\). Its
degree-nine map is unramified away from infinity, with the same
local extension at infinity as at either original end. In particular
it has one point over infinity, of different exponent eighteen,
and the curve has genus one. A function with a double pole only at
that point pulls back to a function of degree four on the sextic.

On a smooth plane sextic the canonical sheaf is \(\cO(3)\).
For any effective divisor \(E\) of degree four, cubics surject onto
its restriction to \(E\). Indeed, in an affine chart containing its
support choose a linear function separating the points and serving
as a parameter at each. Polynomials of degree at most three in this
function interpolate all prescribed jets of total length four.
Thus \(l(K_{\YY}-E)=10-4\), and Riemann--Roch gives
\(l(E)=1\). This contradicts the function of degree four.
\end{proof}

\subsection{The degree-nine map on the quotient}

A genus-one quotient of degree two is unique if it exists. Indeed,
two distinct index-two subfields generate the full function field.
The resulting map to the product of the two elliptic curves is
birational onto its image \(C_0\). The sum of a fibre of each
projection has square two and intersects \(C_0\) in degree four.
The Hodge index theorem \cite[Ch.~V]{Hart} gives \(C_0^2\le8\), whence adjunction bounds
the genus of the normalization by five. This contradicts genus ten.
The automorphism scheme of a smooth curve of genus ten is finite
unramified. Its geometric points are defined over separable
extensions, so uniqueness descends the involution to \(K\).

Suppose now that this involution \(\iota\) exchanges \(P,Q\).
Write \(B\) for the quotient, \(O\in B(K)\) for their common image
and \(w_0=v+c/v\) as above, now with \(c\in K^\times\). The degree-nine
function \(w_0\) has different exponent eighteen at \(O\), accounting
for the entire different by Riemann--Hurwitz. Consequently \(dw_0\)
is a nowhere vanishing regular exact differential on \(B\). Here we
take differentials relative to the field of definition. In a
Weierstrass equation
\[
 Y^2=X_0^3+a_2X_0^2+a_4X_0+a_6
\]
Cartier kills \(dX_0/Y\), since this form spans the same line as
\(dw_0\). Writing \(dX_0/Y=Y^{-3}(Y^2)dX_0\) and extracting the
\(X_0^2\) term over \(\Omega\) gives \(a_2=0\).
Smoothness forces \(a_4\ne0\). A translation by a root of
\(X_0^3+a_4X_0+a_6\) and a scaling using a fourth root of \(-a_4\)
give \(X_0^3-X_0=Y^2\) over \(\ks\).

Since \(dY\) spans the regular differentials, scale \(w_0\) to get
\(dw=dY\). Over \(\Omega\), \(w-Y\) is a cube whose cube root has
poles bounded by \(3O\). Thus \(w-Y\) belongs to the span of
\(1,X_0^3,Y^3\). These three functions are independent over \(\ks\),
so the coefficients of this expansion already lie in \(\ks\).
After subtracting its constant term we obtain
\[
 w=Y+aX_0^3+bY^3=t+\mu v+\nu/v,\qquad
 t,\mu,\nu,a,b\in\ks,\qquad \mu\nu b\ne0 .
\]
Here \(b\ne0\) follows from the pole of order nine. If \(a=0\),
\(Y\) would satisfy a cubic over \(\Omega(v)\) and would lie outside
that field, since its only poles on \(\YY\) have order three at
\(P,Q\). This contradicts primitivity. For \(a\ne0\), elimination
of \(X_0\) gives
\[
 b^3Y^9+a^3Y^6+(1-a^2b)Y^3-a^2Y=w^3-a^2w .
\]

\proofpart{Determination of the coefficients}
Since \(X_0=(w-Y-bY^3)/a-Y^2\), the polynomial just obtained
defines the degree-nine extension \(\Omega(B)/\Omega(w)\).
Adjoining \(v\) gives \(\Omega(\YY)\), as \(v\) is moved by the
involution. The two-root calculation of Lemma~\ref{lem:ell-sextic} applies to
this polynomial after division by \(b^3\). For a second root
\(Y+d_1^3\) we have
\[
 \begin{gathered}
 Y=A d_1^6+d_1^3+H+C_*d_1^{-2},\\
 A=b/a,\qquad H^3=(1-a^2 b)/a^3,\qquad C_*^3=-1/a .
 \end{gathered}
\]
The field generated by the ordered pair over \(\Omega(w)\) is
\(\Omega(d_1,X_0)\), since \(w\) is recovered from \(X_0,Y\)
and \(d_1\) belongs to the two-root field as before.
At \(d_1=\infty\) the
Artin--Schreier equation \(X_0^3-X_0=Y^2\) must be unramified.
Otherwise the pole order of \(Y\) there would be \(3\cdot6\),
giving index \(3\cdot6/3=6\) over \(O\). The local splitting field
over a first root has degree two, because the quadratic base change
from \(w\) to \(v\) has local degree one at each end.

In the polar part of \(Y^2\) the terms of degrees \(12,9,6,4\) in
\(d_1\) are
\[
 A^2 d_1^{12}-A d_1^9+(1-AH)d_1^6-AC_*d_1^4 .
\]
The only other possible positive degrees are three and one.
Reducing modulo
\(h^3-h\) gives coefficients \(A^{2/3}-AC_*\) and
\((1-AH)^{1/3}\) in degrees four and two. Both must vanish.
Thus \(C_*^3=A^{-1}\), \(H=A^{-1}\), and the defining equations
give \(a=-A,\ b=-A^2,\ A^4=1\). Replacing \((X_0,Y,w)\) by
\((a^2X_0,aY,aw)\) and scaling \((t,\mu,\nu)\) accordingly gives
\eqref{eq:1} over \(\ks\). In these coordinates the elimination is
\begin{equation}\tag{6}\label{eq:6}
 \begin{aligned}
 p_9(Y):=Y^9-Y^6+Y^3+Y&=w-w^3,\\
 X_0&=w+Y^3-Y^2-Y .
 \end{aligned}
\end{equation}

\subsection{The splitting field of the one-point cover}

We compute the group of \eqref{eq:6} to establish descent of the
parameters and to verify the ramification of the examples in
Section~\ref{sec:surface}.

\begin{prop}\label{prop:ell-monodromy}
Over an algebraically closed field of characteristic three let \(z\)
be transcendental. The splitting field of \(p_9(Y)=z\) has group
\(\operatorname{P\Gamma L}_2(8)\) on the nine roots and contains a
solution of \(w-w^3=z\). Over the \(w\)-line the group is
\(\PSL_2(8)\). The sole branch point is infinity, with inertia
\(D_{18}\) and lower wild jumps \(1,7\).
\end{prop}
\begin{proof}
Write \(H\) for the group over the \(z\)-line. It is transitive by
the degree of \(p_9\). Fix a root \(y\), and write the others as
\(y+d^3\). Subtraction gives
\[
 y=-d^6+d^3-1-d^{-2},\qquad d=d^3(-d^6+d^3-1-y).
\]
This rational function of \(d\) is separable of degree eight with
index six at infinity. Hence the stabilizer \(H_y\) is transitive
on the eight values of \(d\), and \(3\mid |H_y|\).

\proofpart{An orbit on four-element sets}
With an auxiliary variable \(a\) put
\[
 \begin{aligned}
 F(a)&=\frac{-a^{14}+a^8-a^6+a^2+1}{a^8-a^2},\\
 Q_a(T)&=T^4+aT^3-
 \left(a^2+\frac{a^3}{a^2-1}\right)T^2
 -\frac{(a^2+1)(a+1)^3}{a(a-1)}T
 +\frac{(a+1)^2}{(a-1)^2}.
 \end{aligned}
\]
Multiplication gives
\[
 Q_a(T)Q_{-a}(T)=T^8-T^5+(F(a)+1)T^2+1 .
\]
Set \(F(a)=y\). The numerator and denominator of \(F\) are coprime,
and \(F'(a)=-a^{-3}\), so the extension has degree fourteen and is
separable. The right side is the polynomial for the eight values of
\(d\). As \(a\) is minus the sum of the four roots of \(Q_a\), the
set of four roots determines \(a\) and conversely. Thus \(H_y\)
has an orbit of fourteen four-element sets, closed under complements.

In particular \(H_y\) contains a seven-cycle. Transitivity on eight
letters now gives double transitivity there and triple transitivity
of \(H\) on nine letters. Call the fourteen sets blocks. Each pair
occurs in \(14\binom42/\binom82=3\) blocks. Choose one letter as
\(0\). The seven blocks through \(0\) give seven triples on the
remaining seven letters. Each letter lies in three of these triples.
If a pair lies in \(m\) triples, it lies in \(7-6+m\) complementary
blocks, so \(m=1\). These triples are the lines of a Fano plane.
Indeed label three noncollinear points by a basis of \(\FF_2^3\),
the third point on each of their pairwise lines by the corresponding
sum, and the last point by the sum of all three basis vectors.
The pair condition forces all remaining lines. The fourteen blocks
are exactly the affine planes of \(\FF_2^3\). Every permutation
preserving them is affine, since one fixing zero preserves sums of
distinct nonzero vectors. Thus \(H_y\) embeds in
\(\operatorname{AGL}_3(2)\).

\proofpart{The two-point stabilizer}
Take the second letter \(b\) as the origin of this affine space.
The pointwise stabilizer \(H_{y,b}\) lies in \(\GL_3(2)\) and has
order divisible by \(21\), since it has index eight in \(H_y\).
A cyclic subgroup of order seven acts irreducibly, as the order of
two modulo seven is three. It thus acts by multiplication by
\(\FF_8^\times\) on \(\FF_8\). A normalizing operator preserves
the field algebra generated by these multiplications and induces
a field automorphism. After composition with its inverse the operator
is scalar over \(\FF_8\). The normalizer therefore has order \(21\).
The number of Sylow seven-subgroups of \(H_{y,b}\) is one or eight.
In the latter case \(168\mid |H_{y,b}|\), so \(H_{y,b}=\GL_3(2)\).

In that case \(|H|=9\cdot8\cdot168\), and triple transitivity gives
a setwise stabilizer of order \(144\) for each triple. It acts
faithfully on the complementary six letters. Indeed a permutation
fixing six letters fixes one letter and at least five of the eight
letters of the corresponding affine space, hence is the identity.
This would give a subgroup of index five in \(S_6\), impossible
since the coset action on five letters must kill the simple group
\(A_6\). We conclude that \(H_{y,b}\) is the normalizer of order
\(21\) and \(|H|=1512\).

\proofpart{The translation subgroup}
The pointwise stabilizer of a triple has order three, with generator
\(g\) fixing precisely the triple and acting in two three-cycles on
the complement. This follows from the action of the normalizer
\(\FF_8^\times\rtimes\Gal(\FF_8/\FF_2)\) on the seven nonzero
vectors. Thus a nonidentity element of \(H\) fixes at most three
letters. Take the triple to contain \(y\) and choose an involution
\(j\) swapping its other two letters and fixing \(y\). Such an
involution exists since the inverse image of the transposition
subgroup in the setwise stabilizer has order six.
Every involution fixes exactly one letter, since a two-point
stabilizer has odd order.

We claim that \(j\) centralizes \(g\). Take a Sylow three-subgroup
containing \(g\). Its order is \(27\), and its point stabilizers
have order at most three. It is transitive, so a central element
\(z_0\) of order three acts freely. Write \(g=a_1a_2\) as a product
of disjoint three-cycles. Since \(z_0\) commutes with \(g\), it
preserves each of their supports and cycles the fixed triple.
Replacing it by its inverse if necessary, we have
\(z_0=a_1a_2^{-1}a_3\) with \(a_3\) a cycle on the triple. Indeed
equal exponents on \(a_1,a_2\) would give a single three-cycle in
\(H\) after multiplication by a power of \(g\). Now \(j\) exchanges
the two supports, since an involution preserving each would have
additional fixed points. If \(jgj^{-1}=g^{-1}\), it sends \(a_1\)
to \(a_2^{-1}\), \(a_2\) to \(a_1^{-1}\), and \(a_3\) to
\(a_3^{-1}\). Then \(jz_0j^{-1}z_0^{-1}\) is again a single
three-cycle. This proves the claim.

In the projection \(H_y\to\GL_3(2)\) the image of \(g\) has order
three. Its centralizer there has order three, by the decomposition
into a fixed line and an irreducible plane over \(\FF_2\). Hence
\(j\) is a nonzero translation. Conjugating by the seven-cycle gives
all translations. Identifying the other eight letters with \(\FF_8\)
and \(y\) with infinity, we obtain
\(H_y=\operatorname{A\Gamma L}_1(8)\).
There is also an involution swapping \(0,\infty\) and fixing \(1\).
It normalizes the unique subgroup of order seven in \(H_{0,\infty}\)
and hence acts on \(\FF_8^\times\) by \(x\mapsto x^n\) with
\(n^2\equiv1\pmod7\). It fixes only one letter, so \(n\equiv-1\)
and this is inversion. The affine semilinear group and inversion generate
\(\operatorname{P\Gamma L}_2(8)\), of order \(1512\), proving the
assertion about \(H\).

\proofpart{The cubic base change and inertia}
After \(z=w-w^3\) the group is either \(H\) or its simple subgroup
\(G=\PSL_2(8)\) of index three. Both act doubly transitively. By
\eqref{eq:6} the first-root curve is \(B\), with sole pole \(9O\)
of \(w\) and \(dw=dY\) nowhere vanishing. On the curve of two
distinct roots, put \(D_d=d^4+d^3-d\). Substitution gives
\[
 (X_0-D_d)^3-(X_0-D_d)=1-d^{-2}+d^{-4}.
\]
The pole of order four gives total ramification at zero. At
infinity the cubic extension splits because the residue field is
algebraically closed and the reduced equation is separable. Since \(y\) has pole orders two and six on
the \(d\)-line at these points, and order three at \(O\) on \(B\),
the four points over \(O\) all have index two. Over the complete
field at \(O\) with algebraically closed residue field there is a
unique quadratic extension. It therefore splits all eight remaining
roots, and the total inertia group \(I\) has order eighteen.

The wild subgroup has order nine and acts transitively. Indeed its
orbits are permuted transitively by the quotient of order two and
their number divides nine. It acts freely. If it is noncyclic,
all its nonidentity elements have order three. We show that every element of order three outside
\(G\) fixes a point. Represent it on \(\FF_8^2\) by a semilinear
operator \(T=A\sigma\) with \(\det A=1\) and \(\sigma\) a nonidentity
field automorphism. Then \(T^3=1\), since a scalar of determinant
one is trivial. The operator \(1+T+T^2\) is nonzero by independence
of the three field embeddings, applied to scalar multiples of a
nonzero vector. Any nonzero vector in its image is fixed by \(T\).
Thus a noncyclic wild subgroup would lie in \(G\), whose Sylow
three-subgroups are cyclic by the nonsplit torus
\(\FF_{64}^\times/\FF_8^\times\). This proves cyclicity.

The centralizer of a nine-cycle in \(S_9\) is its own cyclic group.
Hence the involution in \(I\) acts by inversion and \(I=D_{18}\).
This group has no quotient of order three. The group over the
\(w\)-line cannot be \(H\), for its index-three quotient would then
give a nontrivial everywhere unramified cover of \(\PP^1_w\).
Thus it is \(G\), and the drop in degree proves that the original
splitting field contains \(w\).

The different exponent at \(O\) is eighteen, so that of the local
closure is \(2\cdot18+1=37\). For the two lower wild jumps this gives
\[
 37=17+6j_1+2j_2,\qquad j_2\ge3j_1 .
\]
Indeed, if \(s\) generates the wild subgroup, \(s-1\) raises the
order of a power series by at least \(j_1\). Apply
\((s-1)^3=s^3-1\) to a uniformizer. It follows that \(j_1=1\)
and \(j_2=7\).
\end{proof}

\subsection{Descent of the presentation and the surface model}

\proofpart{Comparison of normalized coordinates}
Consider either an element of \(\Gamma\) or an extension of \(\tau\)
to the geometric curve. Denote this action by \(\sigma\). Uniqueness
of the quotient and preservation of the ends show that \(\sigma\)
preserves the elliptic subfield and \(O\). The spaces of functions
with poles bounded by \(2O,3O\) give
\[
 \sigma X_0=\lambda X_0+\beta,\qquad
 \sigma Y=\alpha Y+bX_0+c,\qquad \lambda\alpha\ne0 .
\]
Comparing the terms containing \(Y\) in the equation of \(B\)
gives \(b=c=0\). The remaining terms give
\(\lambda^3=\lambda=\alpha^2\), \(\beta^3=\beta\).
The involution acts on \(v\) by \(v\mapsto\nu/(\mu v)\) and commutes
with \(\sigma\). Thus \(\sigma(\nu/\mu)=\nu/\mu\), so \(\sigma w\)
is affine linear in \(w\). Comparing the independent terms
\(X_0^3,Y^3,Y,1\) gives \(\alpha=\alpha^3=\lambda\), whence
\(\lambda=\alpha=1\) and
\[
 \sigma X_0=X_0+\beta,\qquad \sigma Y=Y,\qquad
 \sigma w=w+\beta,\qquad \beta\in\FF_3 .
\]

All coordinates were chosen over \(\ks\). Applying the comparison
to \(\Gamma\) gives
\(\mu,\nu,t-t^3\in K\) and \(Y\in K(\YY)\). Over \(\Omega(v)\)
the element \(Y\) has degree nine, since \eqref{eq:6} recovers
\(X_0\) and the elliptic subfield together with \(v\) generates
\(\Omega(\YY)\). Consequently \(K(\YY)=K(v,Y)\).
The element \(w-w^3\in K(v)\) is transcendental over \(k\).
Proposition~\ref{prop:ell-monodromy}, applied over \(k\) and then
along \(z\mapsto w-w^3\), shows that the splitting field of the
degree-nine equation over \(K(v)\) contains \(w\). Indeed it contains
one of the three translates of \(w\) by \(\FF_3\), hence all three.
It contains \(t=w-\mu v-\nu/v\) as well. Since \(t-t^3\in K\),
a nontrivial extension \(K(v,t)/K(v)\) would give a quotient of
order three of the simple group \(G\). Thus \(t\in K(v)\cap\ks=K\),
and \(X_0\) descends by \eqref{eq:6}.

Conversely, given \eqref{eq:1}, the quadratic extension from the
\(w\)-line to the \(v\)-line is linearly disjoint from the simple
Galois closure in Proposition~\ref{prop:ell-monodromy}. This holds
over both \(K\) and \(\Omega\), since extension of the algebraically
closed constants \(k\) preserves the group of the one-point cover.
The two simple poles of \(w=t+\mu v+\nu/v\) preserve the local
extensions, hence the inertia and jumps. Over \(B\) the double
cover has involution \(v\mapsto\nu/(\mu v)\), exchanging the two
rational points over \(O\). It branches simply at the eighteen
points above \(w=t\pm\sqrt L\), by the discriminant
\((w-t)^2-L\) and étaleness of the affine part of \(B\).
This also gives genus ten. Pulling back \(1,X_0,Y\) gives three
independent sections of \(3D_+\). Together with
Lemmas~\ref{lem:ell-linear} and~\ref{lem:ell-sextic}, this proves
the geometric equivalences in Theorem~\ref{thm:elliptic}.
For a local parameter at \(O\) defined over \(k\), let
\(a_*\in k^\times\) be the leading polar coefficient of \(w\). In its pullbacks the
leading coefficients of \(1/v,v\) at \(P,Q\) are \(a_*/\nu,a_*/\mu\),
respectively.

\proofpart{Integrality over the parameter line}
At the generic point of each component of a finite \(u\)-fibre,
the rational map from \(U\) to the constant curve \(B/k\) extends
over the local valuation ring by properness. The differential
\(dw=dY\) is regular on \(B\), so its pullback is regular there
as an absolute differential over \(k\). Since \(U\to X\) is étale,
\(du,dv\) give a basis, and
\[
 dw=(t'+\mu'v+\nu'/v)\,du+(\mu-\nu/v^2)\,dv .
\]
The residue of \(v\) is transcendental over \(k\) at every such
generic point. Thus the two terms in the coefficient of \(dv\)
cannot cancel a pole. It follows that \(\mu,\nu\in k[u]\), and
then \(t'\) also has no finite pole. Applying the coordinate
comparison to \(\tau\) now yields
\begin{equation}\tag{7}\label{eq:7}
 \mu,\nu\in\FF_3[u],\qquad
 \tau X_0=X_0+\beta,\qquad \tau Y=Y,\qquad
 \tau t=t+\beta,\qquad \beta\in\FF_3 .
\end{equation}
In particular \(t-t^3\in\FF_3(u)\). For polynomial \(t\),
\eqref{eq:6} is monic with derivative one in \(Y\), with right
side in the original ring. It gives the entire surface \(U\)
after extension of constants by uniqueness of normalization.
When \(t\) has a finite pole one must use the normalization and
check étaleness there. Section~\ref{sec:poles} derives necessary
conditions on these poles.

\proofpart{Constant parameters}
If \(t,L\in k\), then both \(\mu,\nu\) are constants and \(U\)
is the product of a constant open curve and the affine line.
Every element of \(M[q]\) has a representative in the \(9q\)-torsion
of the constant Jacobian, whose geometric points are all defined
over \(k\). Its class on the constant open curve is killed by \(q\),
so pullback to \(U\) supplies that element in the boundary group
\(\Pic(U)[q]\) in \eqref{eq:4}. Thus \(E_m=\cK_m=0\) for every
\(m\). For the rest of the elliptic calculation at least one of
\(t,L\) is nonconstant.

\subsection{Logarithmic differentials on the quotient}

Write \(\mathcal D\) for the \(\FF_3\)-space of Cartier-fixed
relative differentials on \(\YY_\Omega\) with poles bounded by
\(D_+\). We have a natural identification
\[
 M[3]\simeq \big(\mathcal D/\FF_3\ell\big)^\Gamma .
\]
Indeed, over \(\Omega\) represent a class in
\((J(\Omega)/\langle D_0\rangle)[3]\) by a degree-zero divisor
\(A\) and take \(F\) with
\[
 \divi(F)=3A+r(P-Q).
\]
Then \(d_{\Rrel}\log F\) is regular on the open curve and has at
most simple poles at the ends. Changing the choices multiplies
\(F\) by a cube times a power of \(v\), which changes the form by
an element of \(\FF_3\ell\). Conversely every Cartier-fixed form is
a logarithmic differential. For completeness, write it as
\(a\,dv\) and let \(\partial_v\) denote the relative derivation in
this separating variable. Cartier extraction in the basis
\(1,v,v^2\) over the cubes gives \(\partial_v^2a=-a^3\). Thus
\((\partial_v-a)^3=0\), and a nonzero kernel vector \(F\) gives
the desired logarithm. Regularity on the open curve forces all
orders there to be divisible by three. The degree of \(\divi(F)\)
then yields the displayed expression for some \(A,r\).
A vanishing logarithm means \(F\) is a cube, giving injectivity
modulo the line. The construction is equivariant, so the quotient
indeed precedes taking invariants.

For this calculation \(W\) denotes a function. Put
\[
 W=w-t=\mu v+\nu/v,\qquad R=\mu v-\nu/v,\qquad R^2=W^2-L .
\]
On \(B\) let \(\partial\) be the derivation satisfying
\(\partial Y=1\), so \(\partial X_0=Y\). On \(\YY\) take
\(D=v\partial_v\). We have
\[
 \ell=dY/R,\qquad D|_{\Omega(B)}=R\partial,\qquad DR=W .
\]
If \(\eta=d_{\Rrel}\log F\in\mathcal D\), the sum
\(\eta+\iota^*\eta\) is regular, since the two residues add to zero.
It descends to a regular differential on \(B\). At a branch point,
in a parameter \(z\) with \(\iota^*z=-z\), the invariant regular
forms are \(z h(z^2)\,dz\), which verifies regularity downstairs.
The descended form is Cartier-fixed by separable functoriality.
The only such regular form on \(B\) is zero, as \(dY\) is exact
and spans the regular differentials. Hence \(\iota^*\eta=-\eta\).
Since \(\iota^*\ell=-\ell\) and \(\divi(\ell)=9D_+\), we have
\(\eta=x\ell\) with \(x\in\LL_B(10O)\) over \(\Omega\).

The following ordered basis is obtained by listing the pole orders
\(0,2,3,\ldots,10\). We record the coefficient column alongside it.
\begin{equation}\tag{8}\label{eq:8}
 \begin{aligned}
 \mathbf b&=(1,X_0,Y,X_0^2,X_0Y,X_0^3,X_0^2Y,
                  X_0^4,X_0^3Y,X_0^5),\\
 \mathbf c&=(o,a,b,d,e,f,g,h,i,r_*)^{\trans},\qquad x=\mathbf b\mathbf c .
 \end{aligned}
\end{equation}
For an invariant class, \(\sigma x-x\in\FF_3\) for all
\(\sigma\in\Gamma\). All coefficients except \(o\) therefore lie
in \(\Omega^\Gamma=K^{\mathrm{perf}}\). The last coefficient
vanishes precisely when the two residues vanish, by the pole
order ten of the last basis vector.

\subsection{The coefficient equations}

Writing \(x=x_0^3+x_1^3v+x_2^3v^2\) gives
\(x-D^2x=x_0^3\) and \(\cC(x\ell)=x_0\ell\). On the elliptic
subfield the equation for a fixed form becomes
\[
 x^3=x-D^2x=x-W\partial x-(W^2-L)\partial^2x
                  =-\partial^2\big((W^2-L)x\big).
\]
For the basis in \eqref{eq:8} this is the matrix equation
\(\mathbf c^{[3]}=M_0(t,L)\mathbf c\), with entrywise cubing on
the left. Put \(U_0=t^2-L\). The matrix is
\[
 \begingroup
 \setlength{\arraycolsep}{4pt}
 \begin{pmatrix}
 1&-U_0&t&0&0&0&0&0&0&0\\
 0&-t-1&-1&U_0-1&t&1&t&-U_0&t&0\\
 0&t&1&t&-1&0&U_0&0&0&0\\
 0&-1&0&t&-1&0&t-1&-t-1&-1&U_0-1\\
 0&-1&0&-t-1&1&0&t&t&1&t\\
 0&-1&0&-1&0&0&-t-1&-1&0&t\\
 0&0&0&1&0&0&-1&-1&0&-t-1\\
 0&0&0&1&0&0&1&-1&0&-1\\
 0&0&0&0&0&0&1&0&0&1\\
 0&0&0&0&0&0&0&0&0&1
 \end{pmatrix}
 \endgroup .
\]
Indeed, for column \(j\) reduce
\(\mathbf b_j-W\partial\mathbf b_j-(W^2-L)\partial^2\mathbf b_j\)
using \(Y^2=X_0^3-X_0\). Equating this to
\(\sum_n(M_0)_{nj}\mathbf b_n^3\) gives the displayed entries.
The calculation uses
\(\partial(X_0^m)=mX_0^{m-1}Y\) and
\(\partial(X_0^mY)=mX_0^{m+2}+(1-m)X_0^m\).

The first column is the first coordinate vector. If \(t\in k[u]\),
the last nine coefficients are polynomials in a common parameter
\(u^{1/3^N}\). In fact they lie in the corresponding rational
function field for sufficiently large \(N\). A maximal pole order
\(m>0\) among them at any finite point would give order \(3m\)
on the left of the corresponding row and at most \(m\) on the
right. For rational \(t\) we retain the rational function field.

The last row gives \(\delta=r_*\in\FF_3\). Put \(j=f+i^3+i\)
and \(T^3=t\), allowing a further purely inseparable extension.
Row nine gives \(g=i^3-\delta\). Subtracting row seven from row
eight gives \((h-g)^3=-g+t\delta\), so these rows determine
\(h,d\). Rows six, four, two and one now give the remaining
coefficients in succession. In full,
\begin{equation}\tag{9}\label{eq:9}
 \begin{aligned}
 g&=i^3-\delta,\qquad h=i^3-i+\delta T,\\
 d&=i^9-i^3-i+\delta(t+T-1),\qquad f=j-i^3-i,\\
 a&=-d-(t+1)g-h+\delta t-f^3,\\
 e&=-a+dt+(t-1)g-(t+1)h-i+\delta(t^2-L-1)-d^3,\\
 b&=-(t+1)a+(t^2-L-1)d+te+f+tg+(L-t^2)h+it-a^3,\\
 o^3-o&=(L-t^2)a+tb .
 \end{aligned}
\end{equation}
We solve the last equation for \(o\) in \(\Omega\). The corresponding
Artin--Schreier character may vanish, a case needed to account for
the Picard group in \eqref{eq:4}.

Define two additive polynomials \(R_0,S_0\) in \(i,j\), together
with the terms coming from \(\delta\), by
\begin{equation}\tag{10}\label{eq:10}
 \begin{aligned}
 R_0={}&i^{81}-i^{27}t^3+i^{27}+i^9+i^3t-i^3+i-j^9-j^3,\\
 S_0={}&i^{81}t^3+i^{27}(L^3-t^9+t^6-t^3-t-1)\\
      &+i^9(L^3-L+t^6-t^2+t)+i^3(L-t^2+1)+it\\
      &-j^{27}+j^9t^3+j^3t-j^3+j,\\
 R_1={}&t^9+t^6+t^2-T+L^3-L-1,\\
 S_1={}&t^{12}+t^9-t^4-t^3L^3+t^3-t^2-Tt+tL-L^3+1 .
 \end{aligned}
\end{equation}
In rows five and three the right sides minus the left sides are,
respectively,
\[
 -a-(t+1)d+e+t(g+h)+i+t\delta-e^3,\qquad
 ta+b+td-e+(t^2-L)g-b^3 .
\]
Substituting \eqref{eq:9} and using \(T^3=t,\ \delta^3=\delta\)
thus leaves exactly
\begin{equation}\tag{11}\label{eq:11}
 R_0+\delta R_1=0,\qquad S_0+\delta S_1=0 .
\end{equation}
Conversely, a solution \(i,j\in K^{\mathrm{perf}}\),
\(\delta\in\FF_3\) gives all ten rows by \eqref{eq:9}, and the
possible choices of \(o\) differ by \(\FF_3\). Hence it gives a
well-defined class in \(M[3]\). This calculation concerns the
geometric invariants. Descent to the open surface, including its
Picard contribution, will be addressed in
Section~\ref{sec:surface}.

\section{Invariant classes of order three}\label{sec:first}

\begin{prop}\label{prop:first}
Assume \eqref{eq:1}, with $t\in k[u]$ and at least one of $t,L$
nonconstant. Then $\dim_{\FF_3}M[3]\le1$. Equality holds precisely
when, up to the translation in Theorem~\ref{thm:elliptic}, the pair
$(t,L)$ occurs in \eqref{eq:2}. This description of $M[3]$ requires
neither a cube condition on $\mu,\nu$ nor a nonvanishing condition
on $[\psi]$.
\end{prop}

We prove the proposition by solving \eqref{eq:11}. We first
prove that the residues vanish, or equivalently $\delta=0$. We then show
that $i$ is constant and use the action in \eqref{eq:7} to determine
its possible values. We keep the constant coefficient $o$ free until
the final step.

In a rational parameter $\theta$ we use $\deg f=-\ord_\infty f$ for
$f\in k(\theta)^\times$, with $\deg 0=-\infty$. Thus
$\deg f'\le\deg f-1$, where $f'=df/d\theta$. We will repeatedly use
the following observation. A tuple of rational functions, at least
one nonconstant, can be replaced by its simultaneous cube roots in
$k(\theta)$ until some derivative is nonzero. Indeed, the kernel of
the derivative is $k(\theta)^3$, and each step divides every pole
order by three. Polynomial tuples stay polynomial. Identities over
$\FF_3$ persist under this operation. We use it for the coefficient
equations only. All assertions about the original classes will be
made after restoring the original parameters.

\subsection{Elimination for a nonzero last coefficient}

Changing the sign of the form reduces this case to $\delta=1$.
For the elimination we temporarily use $x,d$ as new variables,
independent of the notation for the form and the coefficients in
\eqref{eq:8}. In the perfection of the parameter ring put
\begin{equation}\tag{12}\label{eq:12}
 \begin{gathered}
 x^3=i^3-i+T,\qquad y^3=j,\qquad z^3=L,\qquad b_0^3=z+x+i^2,\\
 d_0=-x^3-x^2-x+y-b_0+i^2+i+1 .
 \end{gathered}
\end{equation}
Replacing $(T,j,L)$ by $(x^3-i^3+i,y^3,(b_0^3-x-i^2)^3)$ in
\eqref{eq:10} gives the ninth power identity
\[
 R_0+R_1=(-d_0^3+d_0-x^3i-x^2+xi+y-1)^9 .
\]
Writing $d=d_0$, we can therefore solve first for $y$ and then for
$b_0$. The inverse substitution is
\begin{equation}\tag{13}\label{eq:13}
 \begin{aligned}
 y&=x^3i+x^2-xi+d^3-d+1,\\
 b_0&=x^3i-x^3-xi-x+d^3+d+i^2+i-1,\\
 z&=b_0^3-x-i^2,\qquad T=x^3-i^3+i .
 \end{aligned}
\end{equation}
In particular $d^3+d$ in $b_0$ comes from $d^3-2d$.
Conversely \eqref{eq:13} gives $d_0=d$ and $R_0+R_1=0$.

Now substitute \eqref{eq:13} and $(j,t,L)=(y^3,T^3,z^3)$ in
$S_0+S_1$. Collecting the terms as cubes gives $S_0+S_1=P_*^3$,
where
\begin{equation}\tag{14}\label{eq:14}
 \begin{aligned}
 P_*={}&-x^{81}i^{27}-d^{81}-x^{54}-x^{36}\\
 &+x^{27}(i^{27}+i^{18}+i^{12}+i^9+i^3)\\
 &-x^{18}i^3+x^{18}-x^{12}i^3-x^{12}\\
 &+x^9(d^9-i^{18}-i^{12}+i^9-i^3-1)\\
 &-x^6i^3+x^4-x^3d^9+x^3i^9+x^3i+x^3+x^2-xi\\
 &+d^{27}(i^9+i^3)-d^9i^3+d^9-d^3i^3+d^3i-d^3-d\\
 &+i^{36}-i^{27}-i^{21}-i^9+i^6+1 .
 \end{aligned}
\end{equation}
By \eqref{eq:13}, the triple $(x,i,d)$ cannot be constant. Choose
$\theta=u^{1/3^h}$ with all three entries in $k[\theta]$ and take
simultaneous cube roots there until their derivatives are not all
zero. Differentiating $P_*=0$ gives
\begin{equation}\tag{15}\label{eq:15}
 d'=(x^3-x-i)x'+(x^3-x+d^3)i' .
\end{equation}

\subsection{Degree bounds and cancellation}

We record the degree argument in a form that also applies to
rational coefficients in Section~\ref{sec:poles}. Write $A,M_0,N$
for the nonnegative pole orders of $x,i,d$ at infinity, assigning
order zero to a regular function. Here $M_0$ denotes an integer.
The terms of \eqref{eq:14} other than $-x^{81}i^{27},-d^{81}$ have
pole order at most
\[
 \max\{54A,\ 27A+27M_0,\ 36M_0,\ 9A+9N,\ 27N+9M_0\}.
\]
If $N$ exceeded both $A+M_0/3$ and $4M_0/9$, then $81N$ would
strictly exceed this maximum and $81A+27M_0$. Consequently
\begin{equation}\tag{16}\label{eq:16}
 N\le\max\{A+M_0/3,\ 4M_0/9\}.
\end{equation}
This comparison is valid at every place. At infinity, if $9A>M_0$
and $\deg i=M_0$, substitution of $N\le A+M_0/3$ in the displayed
maximum gives a strict bound below $81A+27M_0$. Thus
$N=A+M_0/3$ in this case.

\begin{lemma}\label{lem:first-leading}
There is no solution of $P_*=0$ in $k(\theta)$ with at least one
of $x',i',d'$ nonzero and both $i'$ and $x'+(1-i)i'$ polynomial.
\end{lemma}

\begin{proof}
The sum of the terms of \eqref{eq:14} whose exponents are all
multiples of three is the cube
\[
 H^3=P_*-(x^4+x^3i+x^2-xi+d^3i-d).
\]
For use in two of the degree comparisons, the formal partial
derivatives of $H$ are
\[
 \begin{aligned}
 H_x&=-x^3i-x^3+xi-d^3+i^3+1,\qquad H_d=-i-1,\\
 H_i&=x^9i^3+x^9-x^6-x^4-x^3i^3-x^3-x^2
       +d^9-d^3-d-i^6-i .
 \end{aligned}
\]
To obtain these formulas, divide each exponent in the retained
monomials by three and differentiate the resulting polynomial.

\proofpart{The case $i'=0$}
By \eqref{eq:15}, $x'=0$ would give $d'=0$. Thus $x'$ is
nonzero, and it is polynomial by hypothesis. In particular $A>0$.
If $3A\ne M_0$, then
$\deg(x^3-x-i)=\max(3A,M_0)>N$ by \eqref{eq:16}.
This contradicts $\deg d'\le N-1$ in \eqref{eq:15}. This argument
also applies when $i$ vanishes at infinity. For $i=0$ one even
has $N=2A/3$, since $N\le A$ leaves only $-d^{81}$ to cancel
$-x^{54}$ in \eqref{eq:14}.

If $3A=M_0$, the equality case of \eqref{eq:16} gives $N=2A$.
Write $i=q_0^3$ in $k(\theta)$. Then
\[
 (H+q_0(x+d))^3=-x^4-x^2+xi+d,
 \qquad \deg(H+q_0(x+d))\le 4A/3 .
\]
In the derivative of $H+q_0(x+d)$ the term $i^3x'$ has degree
at least $9A$.
Every other term has degree at most $7A-1$, since
$\deg(H_x-i^3)\le6A$, $\deg H_d=3A$ and $\deg q_0=A$.
This is impossible.

\proofpart{The case $i'\ne0$ and $A\le M_0$}
Now $i'$ is a nonzero polynomial, hence $\deg i=M_0>0$.
If $A\le M_0\le3A$, then $3N=3A+M_0$.
In \eqref{eq:15} the term $d^3i'$ has degree at least
$3A+M_0$. The terms with $x'$ have degree at most $4A-1$,
and $(x^3-x)i'$ has degree at most $3A+M_0-1$. Also $\deg d'\le N-1<3A+M_0$, so the leading term cannot cancel.

If $M_0>3A$, then $3N<2M_0$ by \eqref{eq:16}. The six terms
in the definition of $H^3$ give $\deg H<M_0$. In $H_i$ the term
$-i^6$ has strictly largest degree, since $9A+3M_0<6M_0$ and
$9N<6M_0$. Both $H_xx'$ and $H_dd'$ have degree less than $6M_0$.
Thus $\deg H'\ge6M_0$, again a contradiction.

\proofpart{The case $A>M_0>0$ and $i'\ne0$}
Here $N=A+M_0/3$. Put $e=d^3+x^3i$ and combine the first two
terms of \eqref{eq:14} into $-e^{27}$. In the remainder $-x^{54}$
is the unique term of highest degree, since $27A+27M_0<54A$
and $27N+9M_0=27A+18M_0<54A$. Thus $\deg e=2A$.
Equation~\eqref{eq:15} becomes
\[
 d'=x^3\bigl(x'+(1-i)i'\bigr)-(x+i)x'+(e-x)i'.
\]
The last two terms and the left side have degree less than $3A$.
The polynomial in parentheses must vanish. Substitution gives
\[
 d'=(i-xi-i^2+e)i'.
\]
Here $e$ has strictly largest degree in the coefficient of $i'$,
so $\deg d'\ge2A>N-1$, the final contradiction.
\end{proof}

The hypotheses of Lemma~\ref{lem:first-leading} hold for the
polynomial triple obtained from \eqref{eq:13}. This excludes
$\delta\ne0$ for every choice of the constant coefficient $o$.

\subsection{The coefficient \texorpdfstring{$i$}{i} for zero residue}

Take $\delta=0$. When $i=0$, equations \eqref{eq:10}--\eqref{eq:11}
give $j^3=-j$ and $(t^3-t)j=0$. If also $j=0$, then \eqref{eq:9}
leaves only the marked line. Otherwise $j=\pm\zeta$ and
$t\in\FF_3$, giving row A after translation.

Suppose $i\ne0$. Choose a common polynomial ring $k[\theta]$ for
$i,j,t,L$ and take simultaneous cube roots of these four entries
until at least one derivative is nonzero. The equations $R_0=S_0=0$
are preserved. Differentiating $R_0$ gives $i'=-i^3t'$. For
$t'\ne0$ the right side has degree at least $3\deg i$, so
$i'=t'=0$. Write $I^3=i$, $T^3=t$ in the same ring. The cube
root of $R_0=0$ is
\[
 (j+i^3T)^3=i^{27}+i^9+i^3+iT-i+I-j .
\]
Differentiating $S_0=0$ and this identity yields
\[
 j'=(i^9-i^3)L',\qquad I'=i\big((i^8-i^2)L'-T'\big).
\]
Since $\deg I'<\deg i$, the polynomial multiplying $i$ vanishes.
Also $L'=0$ would force $j'=0$, contrary to the choice of the
tuple. We have proved
\begin{equation}\tag{17}\label{eq:17}
 L'\ne0,\qquad T'=c_0L',\qquad c_0=i^8-i^2 .
\end{equation}

\begin{lemma}\label{lem:first-infinity}
Suppose $i,j,t,L$ are rational functions satisfying $R_0=S_0=0$,
with $I^3=i$, $T^3=t$, $I'=0$, $j'=ic_0L'$ and
\eqref{eq:17}. If $L'$ is polynomial, then $i$ has no pole
at infinity.
\end{lemma}

\begin{proof}
Suppose $m=\deg i>0$ and put $n=\deg T$. By \eqref{eq:17},
$n\ge8m+1$. In $R_0$ the term $-i^{27}t^3$ has degree
$27m+9n>81m$ and must cancel against $-j^9$. Thus
$\deg j=n+3m$. In $S_0$ the term $-j^{27}$ has degree $27n+81m$.
All other terms independent of $L$ have degree at most
$\max(81m+9n,27m+27n,27m+18n)$, strictly smaller. The term
linear in $L$ has degree at most $9m+\deg L$, so only
$i^{27}L^3$ can supply the cancellation. This gives
$\deg L=9n+18m$.

Set $b_1=i^3+i$ and $c_1=i-i^3$. The identity for $j'$ makes
$j+c_1^3L$ a cube in $k(\theta)$. Write $r_1^3=j+c_1^3L$ and put
\[
 \begin{aligned}
 \gamma&=i^9T+i^3(-T^3+T^2-T-1)+iT^2-j^3+jT,\\
 G&=-i^9T+i^3(-T^2+T)+i(-T^2+1)+IT+jT-j .
 \end{aligned}
\]
Grouping the terms of $S_0$ gives
$S_0^{1/3}=b_1^3L+\gamma^3+G+r_1$. Eliminating $L$ between this
equation and the one for $r_1^3$ gives
\[
 y=b_1r_1+c_1\gamma,\qquad
 y^3=b_1^3j-c_1^3(G+r_1).
\]
We have $\deg r_1=3n+9m$ and $\deg G\le2n+3m$. Hence the cube
identity bounds $\deg y$ by $n+6m$.

On the other hand $r_1'=-b_1^3L'-G'$. To compute
$y'=-b_1^4L'-b_1G'+c_1\gamma'$, use
\[
 \begin{aligned}
 \gamma'&=(i^9-i^3T-i^3-iT+j)T'+Tj',\\
 G'&=(-i^9+i^3T+i^3+iT+I+j)T'+(T-1)j'+TI' .
 \end{aligned}
\]
Substituting $T'=c_0L'$, $j'=ic_0L'$, $I'=0$ gives
\begin{equation}\tag{18}\label{eq:18}
 \begin{aligned}
 y'/L'={}&(i^{11}-i^5)j+(-i^{12}+i^{10}+i^6-i^4)T\\
 &+(-i^{11}-i^9+i^5+i^3)I-i^{18}-i^{12}+i^4 .
 \end{aligned}
\end{equation}
The degree $n+14m$ of $i^{11}j$ exceeds both $n+12m$ and $18m$.
Since $\deg L'\ge0$, this contradicts $\deg y'\le n+6m-1$.
\end{proof}

For the polynomial tuple the lemma forces $i$ to be constant.
We now determine this constant using the field of definition.

\subsection{The constants and the three parameter families}

If $i\in k^\times$ and $t$ is constant, $R_0=0$ makes $j$
constant. Since $L$ is then nonconstant, the coefficients of
$L^3$ and $L$ in $S_0$ must both vanish. This would give
$i^{27}+i^9=i^3-i^9=0$, or $i^2=-1$ and $i^2=1$ simultaneously.

Suppose $p=\deg t>0$ and $i^2\notin\{1,-1\}$.
The equation $R_0=0$ forces $\deg j=p/3$ and the leading term of
$j^9$ to equal that of $-i^{27}t^3$. Thus the terms
$-i^{27}t^9-j^{27}$ in $S_0$ contribute
$(i^{81}-i^{27})t^9$ in top degree among terms independent of $L$.
Both $i^{81}-i^{27}=(i^3-i)^{27}$ and
$i^{27}+i^9=i^9(i^2+1)^9$ are nonzero. Hence
$\deg L=3p$. With stars denoting leading coefficients, we get
\begin{equation}\tag{19}\label{eq:19}
 -\frac{L_*^3}{t_*^9}
   =\frac{i^{81}-i^{27}}{i^{27}+i^9}
   =\left(\frac{c_0}{i^2+1}\right)^9 .
\end{equation}
The automorphism $\tau$ fixes $\theta=u^{1/3^h}$. By \eqref{eq:7},
all coefficients of $L$ and all nonconstant coefficients of $t$
belong to $\FF_3$. This remains true after the simultaneous cube
roots and for $T$. Since $c_0=i^2(i^2-1)^3\ne0$,
\eqref{eq:17} implies $c_0\in\FF_3^\times$. Equation~\eqref{eq:19}
then gives $i^2\in\FF_3^\times$, a contradiction. Constancy and
the alternatives $i^2=\pm1$ persist on raising the entries back
to their original powers.

We return to the original $t,L$ and take $T^3=t$ in $K^{\mathrm{perf}}$.
Up to changing the sign we have two cases with $i\ne0$.

\proofpart{Row B}
For $i=1$, the cube root of $R_0=0$ is $j^3+j=T-t$.
Writing $j+T=s^3$ gives
\[
 T=-s^9-s^3,\qquad t=-s^{27}-s^9,\qquad j=s^9-s^3 .
\]
The coefficient of $L$ in $S_0$ is zero and that of $L^3$ is
$-1$. Substituting $t,j$ gives $S_0=L_B(s)^3-L^3$.

\proofpart{Row C}
For $i=\zeta$ the first equation gives
$j^3+j=\zeta(T-t)$, so $j=\zeta(T+r)$ with $r\in\FF_3$.
Here the coefficient of $L^3$ vanishes. Substituting $j$ and
using $r^3=r$ gives $S_0=\zeta(L-L_C(T-r))$. Put $s=T-r$ and subtract $r$ from
$X_0,w,t$. The new parameter $t$ equals $s^3$. In the new basis
the coefficient of $X_0^3$ increases by $rh=r\zeta$, as follows
by expanding $(X_0+r)^4$. Thus the new $j$ is $\zeta s$.

In these two cases $s$ is purely inseparable over $K$ and satisfies
$L_B(s)=L$ or $L_C(s)=L$. Both polynomials in $s$ have derivative
$-1$, so $s$ is separable over $K$ as well. It belongs to $K$,
and integrality over $k[u]$ gives $s\in k[u]$. In row A we have
$s=L$. In all three cases $s$ is nonconstant.

For nonconstant $t$, the linear map from $M[3]$ to the coefficient
$i$ is injective by the case $i=0$. The ratio $\deg L/\deg t$
is $2$ in row B and $9$ in row C. The two rows therefore cannot
occur for the same pair, even after translation. Within either
row all possible $i$ lie on
one $\FF_3$-line. For constant $t$ we have only row A, in which
$j$ plays the same role. These facts give the dimension bound in
Proposition~\ref{prop:first}.

\subsection{The logarithmic representatives}

Write $\mathcal A$ for the function obtained from \eqref{eq:8}
and \eqref{eq:9} by setting $o=0$ in the expansion. With
$\psi=o^3-o$, our choices of sign give
\begin{equation}\tag{20}\label{eq:20}
 \begin{array}{c|ccc}
  &\mathrm A&\mathrm B&\mathrm C\\ \hline
 i&0&1&\zeta\\
 j&\zeta&s^9-s^3&\zeta s\\
 \psi&\zeta s&(L-t^2)a+tb&(L-t^2)a+tb
 \end{array}
\end{equation}
The triangular equations \eqref{eq:9} give the remaining
coefficients
\[
 \begin{array}{c|ccc}
  &\mathrm A&\mathrm B&\mathrm C\\ \hline
 a&\zeta&-s^9-1&-\zeta(s^3+1)\\
 b&\zeta&-s^{12}-s^6-s+1&\zeta(-s^9+s^6+s-1)\\
 d&0&-1&\zeta\\
 e&-\zeta&s^9&\zeta\\
 f&\zeta&s^9-s^3+1&\zeta s\\
 g&0&1&-\zeta\\
 h&0&0&\zeta
 \end{array}
\]
In rows B and C respectively, subtracting $h_B^3-h_B$ and
$h_C^3-h_C$ from the last line of \eqref{eq:20} gives
$p_B(s)$ and $\zeta p_C(s)$ in \eqref{eq:2}, where
\[
 \begin{aligned}
 h_B&=s^{15}+s^{13}-s^{12}+s^{11}+s^9-s^7-s^4-s^3+s^2+s,\\
 h_C&=\zeta(s^{10}+s^9-s^7-s^6-s^4-s^3+s).
 \end{aligned}
\]
We use the unreduced $\psi$ in $o^3-o=\psi$. In particular
$(1-\varphi)o=-\psi$ for the Frobenius convention in the
connecting map.

Conversely, choose any solution $o\in\Omega$ of this
Artin--Schreier equation. The substitutions above verify both
equations in \eqref{eq:11}, and \eqref{eq:9} supplies the remaining
rows of the Cartier system. Thus $(o+\mathcal A)\ell$ is Cartier
fixed. Its translates under $\Gamma$ differ from it by
$\FF_3\ell$, since $\mathcal A$ is defined over $K$ and
$\sigma o-o\in\FF_3$. The nonconstant function $\mathcal A$
ensures that the class modulo the marked line is nonzero. This
proves Proposition~\ref{prop:first}, including the case $[\psi]=0$.

\section{Finite poles of the parameter}\label{sec:poles}

\begin{prop}\label{prop:finite-poles}
Suppose \eqref{eq:1} arises from the finite \'etale cover in
\textup{(D0)} and $t$ has a finite pole. Then $M[3]=0$. In
particular $M=0$, $\Pic(U)[3^\infty]=0$ and $E_m=\cK_m=0$ for
every $m\ge1$.
\end{prop}

The hypothesis on the model is essential to the proof. We first
derive a local restriction on $(t,\mu,\nu)$ at each pole from
\'etaleness over the original surface. We then use it in the
rational function equations \eqref{eq:10}--\eqref{eq:11}.

\subsection{A local restriction from the \'etale model}

Fix a finite pole $c$ of $t$, write $r=u-c$, and set
\[
 p=-\ord_c t>0,\qquad m=\min(\ord_c\mu,\ord_c\nu)\ge0.
\]
At the generic point of any component of the fibre of $U$ over
$c$, the completed local field is $\kappa((r))$, with
$\kappa/k(v)$ finite separable. Indeed, the completed local ring
is an unramified extension of $k(v)[[r]]$ with this residue
field, so the coefficient field can be chosen over $k(v)$.

The map to the proper curve $B$ extends over the valuation ring.
The pole of $w$ has order $p$, so the closed point maps to $O$.
As $w$ and $Y$ have pole orders nine and three there, $9\mid p$
and $Y$ has pole order $p/3$. Write
$p_9(Y)=Y^9-Y^6+Y^3+Y$ as in \eqref{eq:6}. Comparison in
$p_9(Y)=w-w^3$ shows that the ninth power of the leading coefficient
of $Y$ belongs to $k$, hence so does the coefficient itself.

The first coefficient of $w-w^3$ outside $k$ occurs at $r^m$.
In fact, writing $\mu_m,\nu_m$ for the coefficients of $r^m$,
the $v$-derivative of that coefficient is
$\mu_m-\nu_m/v^2\ne0$. This uses the extension of $d/dv$ to
$\kappa$ by separability, and applies also when $m=0$.
Consequently $Y$ has a first coefficient outside $k$, say
$\lambda$ at exponent $d$. Let $Y_0$ be the truncation to
exponents below $d$ and put $\Delta=Y-Y_0$. We have
\[
 p_9(Y)-p_9(Y_0)
    =\Delta^9-\Delta^6+(1+Y_0^3)\Delta^3+\Delta .
\]
If $d<p/2$, the minimum of $9d,6d,3d-p,d$ is strictly less than
$d$. At this minimum the coefficient is a nonconstant polynomial
in $\lambda^3$ over $k$. Indeed the possible summands have
distinct powers of $\lambda$, so ties leave a nonconstant
polynomial. Since $\lambda\notin k$ and $k$ is algebraically
closed, $\lambda$ is transcendental over $k$. This coefficient is
outside $k$ and has zero $v$-derivative. As $Y_0\in k((r))$, it
would give the first coefficient of $w-w^3$ outside $k$ up to
addition of an element of $k$, contradicting the nonzero derivative.

We conclude $d\ge p/2$. All four terms in the difference now
have order at least $d$, so the first coefficient outside $k$
occurs no earlier than $d$. In particular
\begin{equation}\tag{P1}\label{eq:P1}
 m\ge d\ge p/2,\qquad \ord_c L\ge p .
\end{equation}
These are necessary conditions for the existence of the model.

Since $w-t$ has order $m\ge d$, the same expansion gives
$p_9(Y_0)\equiv t-t^3\bmod r^d k[[r]]$.
The polynomial
\[
 \frac{p_9(Y_0+r^d Z)-t+t^3}{r^d}
 =\frac{p_9(Y_0)-t+t^3}{r^d}
    +r^{8d}Z^9-r^{5d}Z^6+r^{2d}(1+Y_0^3)Z^3+Z
\]
has integral coefficients because $2d\ge p$. Its reduction has
derivative one and admits a root over $k$. Hensel's lemma gives
$Y_*\in k((r))$ with $p_9(Y_*)=t-t^3$. Equation~\eqref{eq:6}
now supplies a point of $B(k((r)))$ over $w=t$.

\subsection{Change of parameter and regularity of derivatives}

On passing to $\theta=u^{1/3^h}$ all finite orders are multiplied
by $3^h$ and the local point persists. Taking simultaneous cube
roots of $t,L$ in $k(\theta)$ divides both orders by three. Thus
the last inequality in \eqref{eq:P1} holds for these new pairs,
with $p$ the current pole order. A local point also persists on
taking a cube root $\widetilde t$ of $t$ in $k(\theta)$, even
when $L$ is left unchanged. Indeed $Y_*^{1/3}$ satisfies
\[
 p_9(Y_*^{1/3})=\widetilde t-\widetilde t^{\,3}.
\]
It is purely inseparable over the current completed field and
satisfies a separable equation there. It therefore belongs to that
field.

At each stage the pullback of the regular differential $dw$ at
$O$ is regular at every finite pole of the current $t$, by the
valuative criterion applied to the local point. Equivalently, in
a local parameter of $B$ at $O$ one can substitute the integral
power series of the point and differentiate it. It follows that
$t'$ is polynomial. The same holds for $T'$ whenever $T^3=t$ in
the current rational field.

\subsection{Excluding a nonzero residue}

For $\delta=1$, carry out \eqref{eq:12}--\eqref{eq:15} in
$k(\theta)$, taking simultaneous cube roots of $x,i,d$ there
until at least one derivative is nonzero. The expression
$z=b_0^3-x-i^2$ in \eqref{eq:13} stays polynomial, since it is
initially a cube root of $L$ and is replaced by its cube root
at each step. At any place write $A,M_0,N$ for the nonnegative
pole orders of $x,i,d$, and put $e=d^3+x^3i$. Combining the
first two terms of \eqref{eq:14} gives
\begin{equation}\tag{P2}\label{eq:P2}
 \begin{aligned}
 N&\le\max\{A+M_0/3,\ 4M_0/9\},\\
 \max(0,-\ord e)&\le\max\{2A,\ A+M_0,\ 4M_0/3\}.
 \end{aligned}
\end{equation}
Indeed the first bound is \eqref{eq:16}. Substituting it in the
maximum preceding \eqref{eq:16} and dividing by $27$ gives the
second bound.

Suppose $A+M_0>0$ at a finite point. By \eqref{eq:13},
\[
 b_0=e-x^3-xi-x+d+i^2+i-1,\qquad b_0^3=z+x+i^2 .
\]
The second equation bounds the pole order of $b_0$ by
$\max(A,2M_0)/3$. In the first, the bounds in \eqref{eq:P2}
and $A+M_0<\max(3A,2M_0)$ show that only $-x^3$ and $i^2$
can attain $\max(3A,2M_0)$. They must cancel, so $3A=2M_0$.
Differentiating the second equation gives $z'=-x'+ii'$.
As $z'$ is regular and $\ord x'\ge-A-1$, we obtain
\[
 \ord i'\ge M_0-A-1\ge0 ,
\]
where the last inequality follows from $(A,M_0)=(2b,3b)$ for
an integer $b\ge1$. Thus $i'$ has no finite pole. Moreover
$x'+(1-i)i'=i'-z'$ is polynomial. Lemma~\ref{lem:first-leading}
applies at infinity and rules out $\delta=1$. Negating the
solution excludes $\delta=-1$ as well.

\subsection{Pole orders at finite points for zero residue}

Take $\delta=0$. The case $i=0$ gives no nonzero class, since
$t$ has a pole. For $i\in k^\times$, at a pole of $t$ of order
$p$, the leading terms of $R_0$ give a pole of order $p/3$ for
$j$ and identify the leading term of $j^9$ with that of
$-i^{27}t^3$. Since $L$ is regular there, the terms of pole
order $9p$ in $S_0$ force $i^{81}=i^{27}$, so $i=\pm1$.
The substitution in row B, valid in the perfection, now gives
$t=-s^{27}-s^9$ and $L=L_B(s)$. The pole of $t$ would give a
pole of $s$ and hence of $L$, a contradiction.

It remains to exclude nonconstant $i$. Take $i,j,t,L$ in a
common $k(\theta)$ and extract simultaneous cube roots until
their derivatives are not all zero. At a finite pole of $i$ of order
$a>0$, denote the nonnegative pole orders of $t,j$ by $p,b$,
respectively. We claim that
\begin{equation}\tag{P3}\label{eq:P3}
 p=18a,\qquad b=7a .
\end{equation}
In $R_0$ the two candidates of largest order independent of $j$
are $i^{81}$ and $-i^{27}t^3$. Thus $b=9a$ if $p<18a$,
$b=3a+p/3$ if $p>18a$, and $b\le9a$ at equality. In $S_0$
all terms other than $-j^{27}$ have order at most
\[
 \max\{81a+3p,\ 27a+9p,\ 9b+3p\},
\]
using regularity of $L$. If $p<18a$, this maximum is strictly
less than $243a=27b$. If $p>18a$, it is strictly less than
$81a+9p=27b$. For $p=18a$, the term $-i^{27}t^9$ has order
$189a$ and every term other than this one and $-j^{27}$ has
order at most $135a$. Hence $27b=189a$, proving \eqref{eq:P3}.

Write $H_0$ for the sum of the finite pole orders of $i$ and
$l=\deg L$. Equations \eqref{eq:P1} and \eqref{eq:P3} give
\begin{equation}\tag{P4}\label{eq:P4}
 l\ge18H_0,\qquad L'\ne0\ \Longrightarrow\ \deg L'\ge17H_0 .
\end{equation}
Indeed $L$ vanishes to order at least $18a$ at each such pole.
The derivative vanishes there to order at least $18a-1\ge17a$.

\subsection{Vanishing of the first derivatives}

As before, differentiating $R_0=0$ gives $i'=-i^3t'$.
We have proved that $t'$ is polynomial. If $\deg i\ge0$,
the degree bound on $i'$ immediately implies $i'=t'=0$.
We treat separately the case in which $i$ vanishes at infinity
to order $r>0$. Then $H_0\ge r$ by the degree of the divisor of
$i$. Put $p=\max(0,\deg t)$ and $J_0=\deg j$. The equation
$R_0=0$ implies
\[
 9J_0\le\max\{0,\ 3p-27r,\ p-3r\}.
\]
Among the terms of $S_0$ involving $L$, $i^9L^3$ has strictly
largest degree $3l-9r$, since $l\ge18r$. If $p\le6r$, then
$9J_0\le3r$ and all terms independent of $L$ have degree at
most $27r$, below $3l-9r$. Thus $p>6r$.

In this last range the largest degree independent of $L$ is
$9p-27r$, attained only by $-i^{27}t^9$. In fact $6p-9r$
is smaller, and the terms involving $j$ satisfy
\[
 \begin{aligned}
 27J_0&\le\max(9p-81r,3p-9r)<9p-27r,\\
 9J_0+3p&\le\max(6p-27r,4p-3r)<9p-27r .
 \end{aligned}
\]
Equating the two largest degrees and using $l\ge18r$ yields
\begin{equation}\tag{P5}\label{eq:P5}
 l=3p-6r,\qquad p\ge8r .
\end{equation}

Differentiation of $S_0=0$ followed by substitution of
$i'=-i^3t'$ gives
\[
 j'=(i^9-i^3)L'+\big(i^{27}-i^9(1+t)-i-j^3\big)t' .
\]
In particular the term $-i^9tt'$ from differentiating
$-i^9t^2$ remains in this expression. Define
\[
 \begin{aligned}
 H={}&(i^9+i^3)L+i^{27}t+i^9(-t^3+t^2-t-1)\\
     &+i^3t^2+i-j^9+j^3t-j .
 \end{aligned}
\]
Separating the cube $H^3$ from $S_0$ and differentiating $H$
using the formulas for $i',j'$ gives
\[
 \begin{aligned}
 -H^3&=(i^3-i^9)L-i^{27}t-i^9t^2+i^9t-i^3t^2+it+j^3t+j,\\
 H'&=-i^3L'+(-i^3t+i-i^3-j^3)t' .
 \end{aligned}
\]
We have $3J_0\le\max(p-9r,(p-3r)/3)<p-3r$.
By \eqref{eq:P5}, $i^3L$ has degree $3p-9r$ and every other
term in the expression for $-H^3$ has smaller degree. Thus
$\deg H=p-3r$.

If $t'\ne0$, put $h=\deg t'\ge0$. In the expression for $j'$,
the coefficient of $t'$ has degree strictly less than $p-3r$,
and $\deg j'\le J_0-1<p-3r+h$. Since $i^9-i^3$ has degree
$-3r$, we obtain $\deg(i^3L')<p-3r+h$. Consequently the term
$-i^3tt'$ in $H'$ has strictly largest degree $p-3r+h$.
This exceeds $\deg H-1$, a contradiction. We have proved
$i'=t'=0$ in all cases.

\subsection{Differentiating after extraction of a cube root}

Write $I^3=i$ and $T^3=t$ in $k(\theta)$ and put
$c_0=i^8-i^2$. Differentiating the cube root of $R_0=0$ as in
Section~\ref{sec:first} now gives
\begin{equation}\tag{P6}\label{eq:P6}
 R_*=\frac{I'}{i}=c_0L'-T',\qquad j'=ic_0L' .
\end{equation}
Here $T'$ is polynomial. At a finite pole of $i$ of order $a$,
the order of $c_0L'$ is at least $18a-1-8a\ge0$ by
\eqref{eq:P1} and \eqref{eq:P3}. Thus $R_*$ is polynomial, and
the choice of the tuple forces $L'\ne0$, since $L'=0$ would give
$j'=0$ as well. For the degree comparison it suffices that $L'$
and $R_*$ do not both vanish. Since
$\deg R_*\le -2\deg i/3-1$, we have $R_*=0$ when $\deg i\ge0$,
and $\deg R_*\le 2r/3-1$ when $\deg i=-r<0$.

Use $b_1,c_1,\gamma,G,r_1,y$ from the proof of
Lemma~\ref{lem:first-infinity}. The identity for $j'$ in
\eqref{eq:P6} still guarantees that $r_1^3=j+c_1^3L$ has its
cube root in $k(\theta)$. Both
\[
 y^3=b_1^3j-c_1^3(G+r_1),\qquad r_1'=-b_1^3L'-G'
\]
remain valid. Let $Z$ denote the polynomial on the right of
\eqref{eq:18}. In the derivative formulas for $\gamma,G$, put
$T'=c_0L'-R_*$ and $I'=iR_*$. The coefficient of $L'$ in
$y'$ is still $Z$. The coefficient of $R_*$ is
$b_1(G_T-iT)-c_1\gamma_T$, where the partial derivatives in
$T$ hold $i,I,j$ fixed. Thus
\begin{equation}\tag{P7}\label{eq:P7}
 \begin{aligned}
 y'&=ZL'+Z_1R_*,\\
 Z_1&=i^{10}-i^4+(i^3+i)I-i^3j+(i^2+i^4)T .
 \end{aligned}
\end{equation}

\proofpart{A zero of $i$ at infinity}
Suppose $\deg i=-r<0$. By \eqref{eq:P5},
$n=\deg T=p/3\ge8r/3$ and $l=9n-6r$. The bound for $J_0$ gives
\[
 J_0\le\max(n-3r,(n-r)/3)\le n-r .
\]
Since $\deg b_1=\deg c_1=-r$, the equations for $r_1^3$ and
$y^3$ and the expression for $G$ give
\[
 \deg r_1\le3n-3r,\qquad \deg G\le2n-r,\qquad \deg y\le n-2r .
\]
Indeed, $3\deg r_1\le\max(J_0,l-3r)$ and
$3\deg y\le-3r+\max(J_0,2n-r,3n-3r)$. In $Z$ and $Z_1$,
respectively, $-i^4T$ and $i^2T$ have strictly largest degree.
For instance, the terms involving $j$ have degrees at most
$n-6r$ and $n-4r$, and those involving $I$ have degrees at most
$-10r/3$ and $-4r/3$. Thus
\[
 \deg Z=n-4r,\qquad \deg Z_1=n-2r .
\]
If $L'\ne0$, then \eqref{eq:P4} implies
$\deg(ZL')\ge n-4r+17H_0$, exceeding both $\deg y'$ and
$\deg(Z_1R_*)\le n-2r+2r/3-1$. If $L'=0$, the nonzero
polynomial $R_*$ would give $\deg(Z_1R_*)\ge n-2r>\deg y'$.
Both alternatives contradict \eqref{eq:P7}.

\proofpart{A pole of $i$ at infinity}
Here $R_*=0$ and $L'\ne0$. Thus $I'=0$, and \eqref{eq:P6}
implies \eqref{eq:17}. Lemma~\ref{lem:first-infinity} applies
directly to these rational functions and excludes the pole.

\subsection{A nonzero finite value at infinity}

Suppose finally that $i(\infty)=\alpha\in k^\times$ and $i$ is
nonconstant. We have $H_0\ge1$ and $\ord_\infty(i-\alpha)\le H_0$
by counting the poles of $i-\alpha$. Again $R_*=0$ and $L'\ne0$.
The factorization $c_0=i^2(i^2-1)^3$ shows that $c_0$ vanishes
to order at most $3H_0$ at infinity. Hence
$\deg T'=\deg(c_0L')\ge14H_0$ by \eqref{eq:P4}. It follows that
\[
 n=\deg T\ge14H_0+1,\qquad \deg j=n ,
\]
the second equality coming from the terms $-i^{27}t^3-j^9$ in
$R_0$. Its cube root gives
\[
 (j+i^3T)^3=i^{27}+i^9+i^3+iT-i+I-j ,
 \qquad \deg(j+i^3T)\le n/3 .
\]
Replacing $j$ in $Z$ by $(j+i^3T)-i^3T$ gives the coefficient
of $T$ as
\[
 -i^4(i-1)^3(i+1)^3(i^4+i^2-1).
\]
The quartic has formal derivative $i^3-i$ and is nonzero at
$0,1,-1$.
Hence every nonzero root of the coefficient has multiplicity at
most three. The contribution from $T$ has degree at least
$n-3H_0>n/3$. All remaining terms have degree at most $n/3$.
We conclude $\deg Z\ge n-3H_0$.

In $S_0$ the coefficient of $L^3$ is $i^9(i^2+1)^9$, which
vanishes at infinity to order at most $9H_0$. The cubic term
has degree at least $3l-9H_0>l$ by \eqref{eq:P4}, so the
linear term in $L$ cannot cancel it. The terms independent of
$L$ have degree at most $27n$. We obtain $l\le9n+3H_0$ and then
\[
 \deg r_1\le3n+H_0,\qquad \deg G\le2n,\qquad
 \deg y\le n+H_0/3
\]
from the two cube identities. Yet \eqref{eq:P7} gives
$\deg y'=\deg(ZL')\ge n+14H_0$. This contradiction disposes of
the last possible value of $i$ at infinity.

We have excluded every nonzero class in $M[3]$. Every nonzero
element of the $3$-primary torsion group $M$ would have a multiple
of order three, so $M=0$. The remaining assertions of
Proposition~\ref{prop:finite-poles} follow from \eqref{eq:4}
and \eqref{eq:3}.

\section{Excluding invariant points of order nine}\label{sec:witt}

For the covers in \eqref{eq:1}, a second Witt coordinate bounds
the exponent of the entire invariant group.
\begin{proposition}\label{prop:witt}
If at least one of $t,L$ is nonconstant, then
\begin{equation}\tag{21}\label{eq:21}
 M=M[3].
\end{equation}
In particular $M$ is zero off the three families in \eqref{eq:2} and
has order three on each of them.
\end{proposition}

\subsection{The character attached to a representative}

If $t$ has a finite pole, Section~\ref{sec:poles} gives $M[3]=0$,
which implies $M=0$. In the remaining cases a failure of \eqref{eq:21}
would yield, by taking a multiple, a point $T_2\in M$ of exact order
nine. Choose a degree-zero divisor $A$ over $\Omega$ representing
$T_2$ modulo $\langle D_0\rangle$ and a function $F$ with
\[
 \divi(F)=9A+r(P-Q).
\]
For each $\sigma\in\Gamma$ there is a unique $j_\sigma\bmod 9$ with
$[\sigma A-A]=j_\sigma D_0$. Comparing divisors and absorbing a
constant into a ninth power gives
\[
 \frac{\sigma F}{F}=v^{j_\sigma} H_\sigma^9,
 \qquad H_\sigma\in\Omega(\mathcal Y)^\times .
\]
We allow $j$ to have order one, three or nine. Comparing
the positive exponent in this formula with the fractional
character of \eqref{eq:42} gives
$j_\sigma=-9\chi(T_2)(\sigma)\pmod 9$, where one multiplies a rational
representative by $-9$ and then reduces modulo nine.

Since $9A=3(3A)$, the same $F$ represents $3T_2\ne0$ at the
first level. We are therefore in one of the rows of \eqref{eq:20}.
Replacing $T_2,F$ by
$-T_2,F^{-1}$ if necessary and multiplying $F$ by a power of $v$,
we may assume
\[
 x=DF/F=o+\mathcal A,\qquad o^3-o=\psi.
\]
Here and below $\psi$ in a function identity is the actual right
side of \eqref{eq:9} for the chosen row, before Artin--Schreier
reduction. The normalization uses precisely the ambiguity
$\FF_3\ell$ of the first logarithmic differential.

For $i=1,2,3$, write $D_i$ for the coefficient of $T'^i$ in the relative expansion
given by $v\mapsto v(1+T')$, extended uniquely by separability. Thus
$D_1=D$ and $D_2=(D^2-D)/2$. For a nonzero function $g$, write its
Taylor series divided by $g$ as
$1+x_gT'+p_gT'^2+j_g^*T'^3\pmod{T'^4}$. Put
\[
 C(y)=\frac{Dy+y^2-y}{2},\qquad
 p_g=C(x_g),\qquad
 \mathfrak L(g)=(x_g,j_g^*-x_gp_g).
\]
For factors $g,h$ one has $x_{gh}=x_g+x_h$ and
\[
 p_{gh}=p_g+p_h+x_gx_h,\qquad
 j_{gh}^*=j_g^*+j_h^*+x_gp_h+x_hp_g.
\]
The cross terms in the second coordinate are therefore
$-x_g^2x_h-x_gx_h^2$. This is the addition law of
$W_2$, so $\mathfrak L$ is a homomorphism, trivial on ninth powers,
and $\mathfrak L(v^n)=\underline n:=n(1,0)$.

Take $\mathbf z\in W_2(\Omega)$ with
$\sigma\mathbf z-_{W}\mathbf z=\underline{j_\sigma}$.
Indeed the projection to the first coordinate and its kernel are
both additive groups, so two applications of additive Hilbert~90
suffice. The first coordinate has the same Galois differences as
$o$, by the formula for $\sigma F/F$. We may add an invariant Witt
vector to make this coordinate $o$. With $a=\mathcal A$ we have
\begin{equation}\tag{22}\label{eq:22}
 \mathfrak L(F)=\mathbf z+_{W}(a,b),\qquad
 \mathbf z-_{W}\varphi\mathbf z=(c,d),\qquad c=-\psi .
\end{equation}
The fixed field in $\Omega$ is $K^{\mathrm{perf}}$. Consequently
$b\in K^{\mathrm{perf}}(\mathcal Y)$ and $d\in K^{\mathrm{perf}}$.
Only the coefficient field has been perfected.

\subsection{Operators for the second coordinate}

Define operators on $\Omega(\mathcal Y)$ by
\[
 A_0=D-a,\qquad
 J_b=D_3-aD_2+\bigl(a^2-C(a)\bigr)D-a^3+aC(a)-b .
\]
We claim that
\begin{equation}\tag{23}\label{eq:23}
 \begin{aligned}
 a^3-a+D^2a&=c,\qquad Db=D_3a-a^2Da,\\
 J_b^3-J_b&=cA_0^2+(c-c^2)A_0+(c^2+c^3-d)\id .
 \end{aligned}
\end{equation}
The first equality follows from $D^2x=x-x^3$. To see the operator
identity, use the basis $Fv^n$, $0\le n<9$, over the ninth-power
subfield. Such a basis exists because $v$ is a $3$-basis, and all
our operators are linear over that subfield. Dividing the Taylor
series of a function by
\[
 1+aT'+C(a)T'^2+\bigl(b+aC(a)\bigr)T'^3
\]
gives $A_0$ and $J_b$ as its first and third coefficient operators.
In fact the reciprocal has second and third coefficients
$a^2-C(a)$ and $-a^3+aC(a)-b$. On the basis element $Fv^n$,
after division also by $Fv^n$, the pair from the quotient series is
$(X_1,Y_1)=\mathbf z+_{W}\underline n$. Its second Taylor coefficient
is $C(X_1)=\binom{X_1}{2}$, since the rule $p=C(x)$ is preserved by
multiplication and inversion and $DX_1=0$. Thus the eigenvalues of
$A_0,J_b$ are $X_1$ and $\Lambda=Y_1+X_1\binom{X_1}{2}$. Witt
subtraction and expansion give
\[
 \begin{aligned}
 c&=X_1-X_1^3,\qquad
 d=Y_1-Y_1^3+X_1^5-X_1^7,\\
 \Lambda^3-\Lambda
   &=cX_1^2+(c-c^2)X_1+c^2+c^3-d .
 \end{aligned}
\]
This proves the last identity of \eqref{eq:23}. The operators also
commute. On the basis $v^n$ one sees $[D,D_i]=0$ for
$1\le i\le3$. Using the Taylor product rule and the identity
$DC(a)=D_2a+aDa$, one obtains
\[
 \begin{aligned}
 [A_0,J_b]&=\bigl(D_2a+aDa-DC(a)\bigr)D\\
 &\quad +D_3a-aD_2a+a^2Da+aDC(a)-Db\\
 &=D_3a-a^2Da-Db .
 \end{aligned}
\]
The final expression acts by multiplication, proving the remaining
assertion for every possible character $j$.

The coefficient $b$ is regular on the geometric open curve. At each
point there the order of $F$ is divisible by nine. Removing a ninth
power leaves a local unit with the same Taylor quotient through
degree three. The expansion preserves the local ring by
\'etaleness over $\Gm$, and \eqref{eq:22} gives the assertion.

\subsection{A particular solution and its error}

As in Section~\ref{sec:elliptic}, put $W=w-t$, $R=\mu v-\nu/v$.
Let $\partial_{[3]}$ be the third coefficient for $w\mapsto w+H$,
whose first coefficient is $\partial$. The expansions through degree
three are
\begin{equation}\tag{24}\label{eq:24}
 \begin{aligned}
 Y&\longmapsto Y+H+(1-Y^3)H^3,\\
 X_0&\longmapsto X_0+YH-H^2+(Y^3+Y-Y^4)H^3,\\
 H&=RT'+(R-W)T'^2-(R-W)T'^3,\\
 R&\longmapsto R+WT'-(R-W)T'^2+(R-W)T'^3 .
 \end{aligned}
\end{equation}
Indeed, writing $\Delta$ for the increment of $Y$, equation
\eqref{eq:6} gives $\Delta+(1+Y^3)\Delta^3=H-H^3$ through this
order. The formula for $X_0$ follows from the same equation. The
last two lines follow by expanding $(1+T')^{-1}$.

On the elliptic subfield, $D^2=W\partial+R^2\partial^2$ and
$R^2=W^2-L$. Hence \eqref{eq:23} and \eqref{eq:24} give
\[
 D(b-Da)=R f_*,\qquad
 f_*=-\partial a-W\partial^2a+R^2\partial_{[3]}a-a^2\partial a .
\]
Extend $\partial$ to the quadratic field, where $D=R\partial$.
Since $w$ is a $3$-basis, $\partial^3=0$, so $\partial^2 f_*=0$.
It follows that $\partial(Y f_*+Y^2\partial f_*)=f_*$.

For an explicit choice of primitive use the functions
\[
 B_0=1,\qquad B_{2h}=X_0^h\ (h\ge1),\qquad
 B_{2h+3}=X_0^hY\ (h\ge0).
\]
They have the indicated pole orders at $O$ and constitute a basis of
the affine coordinate ring over the coefficient field. For an elliptic
polynomial $E$, define $\operatorname{red}(E)$ by running down from
$\lfloor\operatorname{pole}_O(E)/3\rfloor$ to $2$. At step $n$
subtract the current coefficient of $B_{3n}$ times $B_n^3$. The
leading coefficient of $B_n^3$ is one, and every subtraction leaves
$\partial E$ unchanged. Set
\[
 b_*=Da+\operatorname{red}(Y f_*+Y^2\partial f_*),\qquad
 G_0=1,\qquad G_{r+1}=J_{b_*}G_r\quad(0\le r<3).
\]
Then $Db_*=D_3a-a^2Da$. Define the error by
\begin{equation}\tag{25}\label{eq:25}
 H_*=G_3-G_1-c(a^2-Da)+(c-c^2)a-c^2-c^3 .
\end{equation}

Since $D(b-b_*)=0$, there is a $\xi\in K^{\mathrm{perf}}(\mathcal Y)$
with $b-b_*=\xi^3$, regular on the open curve. Write $J_*=J_{b_*}$
and let $M_h$ denote multiplication by $h$. The product rule gives
\[
 [J_*,M_{\xi^3}]=M_{(D\xi)^3},\qquad
 [J_*,[J_*,M_{\xi^3}]]=M_{(D^2\xi)^3}.
\]
Indeed the first two Taylor coefficients of a cube vanish and
the third is the cube of its first derivative before cubing.
The first commutator commutes with $M_{\xi^3}$. Expanding
$(J_*-M_{\xi^3})^3$ in characteristic three therefore gives
$J_*^3-M_{\xi^9}-M_{(D^2\xi)^3}$. Evaluating \eqref{eq:23} on $1$
now yields
\begin{equation}\tag{26}\label{eq:26}
 (\xi^3-\xi+D^2\xi)^3=H_*+d .
\end{equation}
In particular the second constant $d$ is still present.

\subsection{Expansion on the elliptic quotient}

We give the polynomial computations needed from \eqref{eq:25}.
Throughout this calculation $s$ is an indeterminate and the input
$a,c$ comes from \eqref{eq:9} and \eqref{eq:20}. The expansion is
\[
 H_*=\sum_{n\in\{0,2,3,\ldots,12\}}h_n(s)B_n^9,
 \qquad h_n\in\FF_9[s].
\]
Here are the degree in $s$, the number of monomials in normal form,
the pole order at $O$, and the top two coefficients.
\begin{equation}\tag{27}\label{eq:27}
 \begin{array}{c|rrr|ll}
  &\deg_s H_*&\#\text{ terms}&\text{pole order}&h_{12}&h_{11}\\ \hline
 \mathrm A&4&55&99&0&\zeta\\
 \mathrm B&156&983&108&-1&-s^{27}+s^9-1\\
 \mathrm C&117&570&108&\zeta&\zeta s^3
 \end{array}
\end{equation}
For clarity, the following gives a coefficient algorithm to verify
the expansion and to compute all lower terms used below.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Use the monomials $s^iX_0^jY^eR^f$ over $\FF_9$, $e,f\in\{0,1\}$.
After multiplying, replace $R^2$ by $(w-t)^2-L$ and $Y^2$ by
$X_0^3-X_0$. For a monomial $X_0^jY^eR^f$ the coefficients $D_i$
are obtained by multiplying the series in \eqref{eq:24} with
exponents $j,e,f$ modulo $T'^4$. The first two lines alone give
$\partial$ and $\partial_{[3]}$ before substituting for $H$.
\item Compute $b_*$ by the descending subtraction above. In rows
A, B, C its normal form has $29,232,183$ monomials, respectively.
For each of the three steps put
$P_0=G_r$ and $P_i=D_iG_r$ for $1\le i\le3$. Compute
\[
 \begin{aligned}
 Q_0&=P_0, & Q_1&=P_1-aQ_0,\\
 Q_2&=P_2-aQ_1-C(a)Q_0,\qquad
 &G_{r+1}&=P_3-aQ_2-C(a)Q_1-(b_*+aC(a))Q_0 .
 \end{aligned}
\]
This is division through the third coefficient.
\item Form $E=H_*$ by \eqref{eq:25}. The coefficients of $R$ vanish.
In descending order $n=12,11,\ldots,2,0$ set $h_n=[B_{9n}]E$,
then replace $E$ by $E-h_nB_n^9$. Here $[B_j]$ extracts the
coefficient in the ordinary $B$-basis. The remainder is zero in all
three rows. For either this division or the analogous division
by cubes below one can use
\[
 B_{2h}^q=X_0^{qh},\qquad
 B_{2h+3}^q=X_0^{qh}Y(X_0^3-X_0)^{(q-1)/2}
 \quad(q=3,9).
\]
\end{enumerate}

The involution of the quadratic cover sends $R$ to $-R$ and
commutes with $D^2$. Since \eqref{eq:26} is additive with invariant
right hand side, averaging a solution with its pullback gives a
solution on $B$, still regular away from $O$. The differential $dw$
is a local generator at $O$, so $\partial$ increases pole order by
at most one. It follows that $D^2$ increases it by at most twenty.
If $\xi$ had pole order $n>12$, then $3n>n+20$ and the left hand
side of \eqref{eq:26} would have pole order $9n>108$. Thus we may
take $\xi\in\mathcal L_B(12O)$ over $K^{\mathrm{perf}}$.

Put $s=S^9$ and initialize $K_*=H_*^{1/3}$ after this substitution.
The expansion in powers $B_j^3$ is obtained by taking the cube
roots of $h_j(S^9)$. For $n=12$ and then $n=11$ take $a_n$ to be
the cube root of the current coefficient of $B_n^3$ in $K_*$. Make
the replacement
\[
 K_*\longleftarrow
 K_*-\bigl((a_n B_n)^3-a_nB_n+D^2(a_nB_n)\bigr).
\]
At each step the coefficient of $B_n$ in the remaining unknown
is $a_n$, since $3n>n+20$. Subtract $a_nB_n$ from the unknown
at the same time. Also $g-D^2g$ is a cube for every $g$ in
this function field, by $D^3=D$. In particular the expansion in the
$B_j^3$ continues to exist. The pairs $(a_{12},a_{11})$ are
$(0,\zeta)$, $(-1,-S^{27}+S^9-1)$, $(\zeta,\zeta S^3)$, respectively.
After the two subtractions the remaining unknown has pole order
at most ten.

\subsection{Reduction to two additive equations}

Write $\mathbf p=(p_0,\ldots,p_9)^{\trans}$ for the coefficients
of the resulting $K_*$ on the cubes of \eqref{eq:8}, in that order,
and $\mathbf v$ for the coefficients of the remaining unknown on
\eqref{eq:8}. Taking the cube root of \eqref{eq:26} gives
\begin{equation}\tag{28}\label{eq:28}
 \mathbf v^{[3]}=M_0(t,L)\mathbf v+\mathbf p+d^{1/3}\mathbf e_0 ,
\end{equation}
where $[3]$ denotes coordinatewise cubing and $\mathbf e_0$ is the
first unit vector. All rows after the first are independent of both
the first unknown and $d$. Their inhomogeneous terms lie in $\FF_9[S]$.
Take a common parameter $z=u^{1/3^N}$ for which all coefficients
belong to $k(z)$ and $S\in k[z]$. The nine unknowns after the first
belong to $k[z]$. Indeed, a largest finite pole of order $h>0$
among them would give a pole of order $3h$ on the left of its row
and at most $h$ on the right. We impose no condition that these
unknowns be polynomials in $S$.

Temporarily denote the entries of $\mathbf v$ by
$(o_1,a,b,d_1,e,f,g,h,I,m)$, so $a,b$ now mean scalar coefficients.
The last equation is $m^3-m=p_9$. The preceding coefficient procedure
gives, in order,
\[
 \begin{array}{c|l}
   &p_9\\ \hline
 \mathrm A&\zeta\\
 \mathrm B&S^{108}+S^{54}-S^{36}-S^{18}+S^9-S^3\\
 \mathrm C&\zeta(S^{81}-S^{54}+S^{27}-S^{18}-S^9-S^3-1).
 \end{array}
\]
One can remove a highest term $aS^{3j}$ by subtracting $b^3-b$ for
$b=a^{1/3}S^j$. For a residual constant $\pm\zeta$ take $b$ equal
to that constant. This gives $m=m_*+r$ with all $r\in\FF_3$ allowed,
where the three choices of $m_*$ are
\[
 \zeta,\qquad S^{36}+S^{18}+S^3,\qquad
 \zeta(-S^{27}+S^{18}+S^3-1).
\]

Set $J_1=f+I^3+I$. The ninth, seventh and eighth rows of
\eqref{eq:28}, by substitution, give
\[
 \begin{aligned}
 g&=I^3-m-p_8,\\
 h&=g-I+\bigl((1+t)m+p_8+p_7-p_6\bigr)^{1/3},\\
 d_1&=h^3-g+h+m-p_7 .
 \end{aligned}
\]
All $p_j$ belong to $\FF_9[S^3]$. Indeed, the coefficients
$h_j(S^9)^{1/3}$ and both $a_n$ do, and $D^2$ on $B$ only
uses $t(S^9),L(S^9)$ as parameters. Thus the radicand for $h$
also belongs to $\FF_9[S^3]$. Next
recover the coefficients
\[
 \begin{aligned}
 f&=J_1-I^3-I,\\
 a&=-d_1-(t+1)g-h+tm+p_5-f^3,\\
 e&=-a+d_1t+(t-1)g-(t+1)h-I+(t^2-L-1)m+p_3-d_1^3,\\
 b&=-(t+1)a+(t^2-L-1)d_1+te+f+tg+(L-t^2)h+It+p_1-a^3 .
 \end{aligned}
\]
In these expressions set $I=J_1=0$ and compute
\[
 \begin{aligned}
 A&=e^3+a+(t+1)d_1-e-tg-th-I-tm-p_4,\\
 B&=b^3-ta-b-td_1+e-(t^2-L)g-p_2 .
 \end{aligned}
\]
All the recovery operations, including extraction of cube roots,
are $\FF_3$-linear in the unknowns and the inhomogeneous data.
Hence the change on restoring $I,J_1$ is the homogeneous
calculation with $m=0$ and $\mathbf p=0$. Its contribution to
the two residuals is $-R_0,-S_0$ by \eqref{eq:10}. Thus the two
remaining nonconstant rows read
\begin{equation}\tag{29}\label{eq:29}
 R_0(I,J_1)=A(S),\qquad S_0(I,J_1)=B(S).
\end{equation}
Here $A,B\in\FF_9[S]$, and the parameters in the operators are
$t=t(S^9)$ and $L=L(S^9)$ from \eqref{eq:2}.

\subsection{The order of the cube-root operations}

First work in the common parameter ring $k[z]$, using primes for
$d/dz$. If $S'=0$, differentiation of \eqref{eq:29} gives $I'=0$
and $J_1'+tI'=0$. All three polynomials $S,I,J_1$ have cube roots
in $k[z]$. Replace them together by those roots and take cube roots
of the equations. This merely conjugates the coefficients in
$\FF_9$, replacing $\zeta$ by $-\zeta$ if necessary and fixing $r$.
Repeat until $S'\ne0$, which is possible since $S$ is nonconstant.
In the formulas below $\zeta$ denotes the resulting choice of square
root of $-1$.

Keep this $S$ fixed from now on. Let $N(P)$ retain the terms of
$P\in\FF_9[S]$ with exponents prime to three. While $t,L$ are
polynomials in $S^3$, set
\[
 I_0=N(A),\qquad J_0=N(B-tI_0).
\]
Differentiating \eqref{eq:29} gives $I'=A'$ and $J_1'=B'-tI'$.
Thus $I-I_0,J_1-J_0$ are cubes in $k[z]$. The two residual
polynomials after subtracting $R_0(I_0,J_0),S_0(I_0,J_0)$ are
cubes in $\FF_9[S]$ as well, since the only terms outside
$\FF_9[S^3]$ in the operators can come from $I_0$ and $tI_0+J_0$.
Use the cube roots of the differences as new unknowns and set
\begin{equation}\tag{30}\label{eq:30}
 (t,L,A,B)\longleftarrow
 \bigl(t^{1/3},L^{1/3},(A-R_0(I_0,J_0))^{1/3},
                   (B-S_0(I_0,J_0))^{1/3}\bigr).
\end{equation}
Additivity preserves the form of \eqref{eq:29}. Apply this operation
exactly twice, so that $t,L$ are now the entries of \eqref{eq:2}
evaluated at $S$.

For use in the degree argument we record the finite computations in
\eqref{eq:29}--\eqref{eq:30}. For the three rows, the ordered pairs
of successive $I_0$ are
\[
 (0,\zeta S),\qquad
 (-S,S^{28}-S^{10}-S^4-S^2),\qquad
 (\zeta S,\zeta S^4).
\]
The following entries are independent of $r$, with all degrees taken
in $S$ and $A_S=dA/dS$.
\begin{equation}\tag{31}\label{eq:31}
 \begin{array}{c|rr|rr|r|c}
  &\deg t&\deg L&\deg A&\deg B&\deg A_S&\operatorname{lc}(A_S)\\ \hline
 \mathrm B&27&54&756&837&54&-1\\
 \mathrm C&3&27&270&495&54&-\zeta
 \end{array}
\end{equation}
For row A the complete result is
\begin{equation}\tag{32}\label{eq:32}
 \begin{aligned}
 A&=\zeta(S^{27}+S^9+S^3-S)+r(-S^3+S+1),\\
 B&=\zeta(-S^{12}-S^6-S^4+S^2)+r(S^3-1).
 \end{aligned}
\end{equation}
For an explicit way to reproduce the entries, store each polynomial
$P$ as its finite list of coefficients $P_j=[S^j]P$. Products use
convolution. In the descending divisions following \eqref{eq:27},
initialize the coefficient of $B_n^3$ in $K_*$ as
$\sum_j ([s^j]h_n)^3 S^{3j}$, since cubing is its own inverse
on $\FF_9$.
After the two pole corrections, the numbers of nonzero terms in
$p_0,\ldots,p_9$ are
\[
 \begin{array}{c|rrrrrrrrrr}
 \mathrm A&4&5&4&2&1&1&2&1&1&1\\
 \mathrm B&72&91&66&57&60&38&35&26&14&6\\
 \mathrm C&55&61&39&40&23&21&20&17&9&7 .
 \end{array}
\]
Substitute $m_*+r$ and $I=J_1=0$ in the recovery formulas, then
at each step of \eqref{eq:30} retain the entries $3j+1,3j+2$
to compute $I_0,J_0$. For every cube root in that step the new
entry $j$ is the cube of the old entry $3j$. In rows B and C the
leading terms of the resulting pairs $(A,B)$ are respectively
$(-S^{756},S^{837})$ and $(\zeta S^{270},-\zeta S^{495})$.
In each row the highest exponent of $A$ prime to three is $55$,
with coefficient $-1$ and $-\zeta$, respectively. This gives the
last two columns of \eqref{eq:31}. All of these operations take
place before substitution of the polynomial $S(z)$.

\subsection{The degree contradiction}

Put $n=\deg_z S>0$, $m=\max(0,\deg_z I)$ and
$l=\max(0,\deg_z J_1)$. Here $m$ denotes a degree.

\proofpart{Rows B and C}
Since $t'=0$, the first equation gives $I'=A_S S'$. By
\eqref{eq:31} we have $m\ge54n+1$. In $R_0$, the term $I^{81}$
has degree $81m>756n$. The other terms in $I$ have degrees at most
$\max(27m+81n,9m,3m+27n,m)<81m$. The only possible cancellation
is therefore with $J_1^9$, forcing $l=9m$. In $S_0$ the degree of
$J_1^{27}$ is now $243m$. All other terms have degrees bounded by
\[
 \max\{81m+81n,\ 27m+243n,\ 9l+81n\}<243m.
\]
Also $837n<243m$. This contradicts the second equation.

\proofpart{Row A}
Here $t=0$ and $L=S$. If $m>n/3$, then $81m>27n$, so the first
equation again gives $l=9m$. In the second equation $243m$ exceeds
$27m+3n$, $3l$ and $12n$, giving the same contradiction. Hence
$m\le n/3$. The terms in $I$ in the second equation now have degree
at most $27m+3n\le12n$, and therefore $27l\le12n$.
Put $U_1=I^3+\zeta S$. Differentiating the second equation gives
\[
 J_1'=(U_1^3-U_1)S',\qquad U_1'=\zeta S'\ne0.
\]
Thus $3\deg_z U_1<l\le4n/9$. Substitution of $I^3=U_1-\zeta S$
in the first equation gives
\[
 \begin{aligned}
 0={}&\zeta S^9+rS^3-(\zeta+r)S-r\\
    &+U_1^{27}+U_1^9+U_1^3-U_1+I-J_1^9-J_1^3 .
 \end{aligned}
\]
The first term has degree $9n$ and every other term has degree at
most $4n$. This final contradiction proves Proposition~\ref{prop:witt}.
The argument includes lifts with trivial first character and uses
no divisibility assumption on $\Pic(U)[3^\infty]$.

\Needspace{7\baselineskip}
\section{The criterion on the open surface}\label{sec:surface}

For nonconstant $(t,L)$, equations \eqref{eq:4} and \eqref{eq:21}
imply that cocycles and kernels stabilize at the first level.
It remains to determine which geometric classes in the three rows
of \eqref{eq:2} yield nonzero classes on the given surface.

\subsection{The parameter and the splitting field}

In a parameter on $B$ at $O$ defined
over $k$, let $a_*$ be the leading polar coefficient of $w$. Then
\[
 A_\times=a_*^2/L,\qquad
 A_\times\in K^{3^j}\ \Longleftrightarrow\ s\in K^{3^j}
 \qquad(j=1,2).
\]
Indeed, the derivatives of the three polynomials giving $L$ in $s$
are $1,-1,-1$. Thus $dL/du=0$ precisely when $ds/du=0$. Since the
polynomials are over $\FF_3$, taking a cube root gives the same
test a second time. For $s\notin K^3$ all kernels vanish by
\cite[Corollary~1.1]{Picard}. We assume $s\in K^3$ in the surface
calculation that follows.

For row A, $\psi=\zeta s$. For rows B and C the unreduced
polynomials from \eqref{eq:20} are respectively
\[
 \begin{aligned}
 &s^{45}+s^{39}-s^{36}+s^{33}+s^{28}+s^{27}
       -s^{21}-s^{15}-s^{10}+s^9+s^6-s^3+s,\\
 &\zeta(-s^{30}-s^{27}+s^{21}+s^{18}+s^{12}+s^6-s^4+s).
 \end{aligned}
\]
Over $k(s)$ the reduced right sides in rows B and C have a
single pole of order $28$ and $10$, respectively. Either order
$h$ is prime to three, so the Artin--Schreier extension has
degree three, with different exponent $2(h+1)$ at infinity and
no other ramification. Riemann--Hurwitz gives genus $h-1$, hence
$27$ and $9$. If the class became zero after any nonconstant
substitution $s=s(u)$, the corresponding function field would
embed in $k(u)$. This contradicts L\"uroth's theorem, which also
applies to inseparable substitutions. In row A reduction after
substitution is essential.

Use the first solution $x=o+\mathcal A$ of \eqref{eq:20}, with
$o^3-o=\psi$. Set
\begin{equation}\tag{33}\label{eq:33}
 K'=K(o),\qquad \chi_o(\sigma)=\sigma o-o,\qquad
 V_0=v/\nu,\qquad F^+=1+Dx-x^2 .
\end{equation}
The character $\chi_o$ takes values in $\FF_3$. The function $Dx$
is anti-invariant under the quadratic involution, while $1-x^2$
is invariant. Moreover $Dx$ cannot vanish, since $D^2x=x-x^3$
would then imply $x\in\FF_3$. Thus $F^+\ne0$, and differentiating
gives $DF^+=xF^+$.

\subsection{Absolute differentials and orders along the fibres}

In $K'(\mathcal Y)$ write $w=t+LV_0+1/V_0$. The derivation in $u$
holding $V_0$ fixed kills $s,t,L$ and $o$, since $s\in K^3$ and
$o^3-o=\psi(s)$. It kills $w$, then $Y,X_0$ by \eqref{eq:6},
and also $R=LV_0-1/V_0$. Thus it kills $x$ and $F^+$. Since
$K'(\mathcal Y)$ is separable over $k(u,V_0)$, the two derivations
in these coordinates determine the absolute differential. We obtain
\begin{equation}\tag{34}\label{eq:34}
 \dlog F^+=x\,\dlog V_0,\qquad
 \frac{\sigma F^+}{F^+}\in
 V_0^{\chi_o(\sigma)}K'(\mathcal Y)^{\times3}.
\end{equation}
For the second assertion take the difference of the first equality
and its Galois translate. A function with zero absolute differential
is a cube.

Take the finite \'etale cover of the affine $u$-line given by
$o^3-o=\psi(s(u))$, choosing one component when it splits. On the
pullback of $U$, the function $x$ is regular everywhere, by the
polynomial model \eqref{eq:6} and the coefficients in \eqref{eq:9}.
Fix a point above a finite $c\in k$, and use this same point for
every component of the fibre. Put $n_c=\ord_c\nu$. At each prime
component $Z$ above this point, \eqref{eq:34} gives
\begin{equation}\tag{35}\label{eq:35}
 \ord_Z F^+\bmod 3=-n_c\,\bar x_Z
 \quad\text{in }\kappa(Z).
\end{equation}
In fact $u-c$ has order one by \'etaleness. On a smooth surface
over the perfect field $k$ a local equation $\pi_Z$ of a prime
divisor gives a nonzero conormal at its generic point. Writing
a function as $\pi_Z^n$ times a unit shows that the residue of its
absolute logarithmic differential is $n\bmod 3$. Here $v$ is a
unit and the only contribution on the right is from $-\dlog\nu$.
If $3\nmid n_c$ then $\bar x_Z\in\FF_3$. At every other vertical
prime, and at every horizontal prime, the right hand differential
is regular and the order is divisible by three. This calculation
also covers horizontal residue fields inseparable over $K$.

If $3\mid n_c$ for every finite $c$, factorization in $k[u]$ shows
that $\nu$ is a cube. Since $L$ is a cube, so is $\mu=L/\nu$.
Now $f=(F^+)^{-1}$ has divisor divisible by three on the entire
pullback of $U$ and
\[
 \frac{\sigma f}{f}\equiv v^{-\chi_o(\sigma)}
                    \pmod{K'(\mathcal Y)^{\times3}} .
\]
With the sign convention $1-\varphi$ of \cite[\S3]{Hao}, the
Artin--Schreier input is $o-o^3=-\psi$. Its connecting cocycle
is $v^{\chi_o(\sigma)}$. Thus $f$ supplies a single compensating
section for that cocycle on the whole surface.

\subsection{Necessity and the Picard contribution}

Restore $W$ to its meaning as the curve of ordered pairs of distinct
sheets. Suppose $3\nmid n_c$ for some $c$. Both $\nu$ and $\mu$
then vanish at $c$, because their nonnegative orders sum to a
multiple of three. The fibre is obtained by setting $w=t(c)$ in
\eqref{eq:6}. Its nine simple roots give nine disjoint copies of
$\Gm$, all with multiplicity one.

The function $\mathcal A$ takes at least two different values at
the corresponding nine points of $B$. Indeed, if the common value
were $a_0$, the quotient $(\mathcal A-a_0)/(w-t(c))$ would be
regular on $B$, since the denominator has nine simple zeros and
pole order nine and the numerator has pole order at most nine.
This would make $\mathcal A-a_0$ a constant multiple of $w-t(c)$.
In row A, $\mathcal A$ has pole order exactly six. In rows B and C
its coefficient of $X_0^2Y$ is $i^3\ne0$, whereas the corresponding
coefficient in $w$ is zero. Both tests hold after specialization.

We explain why an arbitrary cocycle must retain these differences.
Over $K'$ the function $F^+$ defines a section on the generic open
curve by \eqref{eq:34}. Its geometric class generates $M$, since
its relative logarithmic differential is $x\ell$. Suppose a nonzero
cocycle at depth one on $U/X$ is represented by $F_1$ on the
ordered pairs. Up to inversion its image in \eqref{eq:4} equals
the class of $F^+$. Therefore $F_1/\delta F^+$ is a cube over
$\Omega(W)$ and already a cube in $K'(W)$. For the last assertion,
both functions have orders divisible by three on the generic open
curve and satisfy the triple intersection identity modulo cubes.
The argument of Section~\ref{sec:cocycles} over $K'$ first gives
$F_1/\delta F^+=c_0 h^3$ by descent of the divisor at the ends and
on the open curve. On the component of three distinct sheets the
identity implies that $c_0$ is a cube in the closure field, hence
in $K'$ by geometric integrality.

On the fibre in question, every ordered pair $Z_1,Z_2$ of distinct
components gives an ordered pair component with projections of
multiplicity one. By \eqref{eq:35} its order for $\delta F^+$ is
\[
 -n_c(\bar x_{Z_2}-\bar x_{Z_1})\pmod3.
\]
Some difference is nonzero, whereas the order of $F_1$ on every
component must be divisible by three. Changing the branch of $o$
translates all values together and leaves the differences unchanged.
This excludes every nonzero cocycle if one $n_c$ fails the test,
including the case $[\psi]=0$ in which $K'=K$.

Suppose now that $\mu,\nu$ are cubes. If $[\psi]=0$, then $o$ can
be chosen in $k[u]$ and $F^+$ gives a section on $U$ itself. Its
boundary maps to a generator of $M$. Thus the whole cocycle group
is accounted for by $\Pic(U)[3]$ and $E_1=0$.
If $[\psi]\ne0$, the connecting class of $-\psi$ vanishes on $U$
by the compensating section above, and is nonzero on $X$. Indeed,
if it became a boundary even on the generic base, the cocycle
$v^{\chi_o(\sigma)}$ on the cyclic splitting cover would be the
difference of a section of $\sL_1$ on $\Spec K'[v^{\pm1}]$.
Every such section is represented by a unit, since this ring is
factorial. The $v$-exponent in the difference of a unit and its
translate is zero, contrary to $\chi_o\ne0$. Thus this marked class
generates $E_1$ by \eqref{eq:4} and \eqref{eq:21}.

In particular, whenever $t,L$ are not both constant we have
\begin{equation}\tag{36}\label{eq:36}
 \Pic(U)[3^\infty]\simeq
 \begin{cases}
 \Z/3 &\text{in row A with }[\psi]=0\text{ and }\mu,\nu\in k[u]^3,\\
 0 &\text{otherwise}.
 \end{cases}
\end{equation}
For $A_\times\notin K^3$ this follows from divisibility
\cite[Theorem~A]{Picard} and the exponent bound given by
\eqref{eq:4}, \eqref{eq:21}. In the other cases the preceding
calculation determines the boundary subgroup. In particular,
the first case of \eqref{eq:36} gives a nonzero geometric direction
whose entire contribution is a boundary on the surface.

\subsection{The return and periodic representatives}

By \eqref{eq:7}, $\tau$ sends $X_0$ to $X_0+\beta$ and fixes $Y$
and $\ell$. In rows B and C the coefficient of $X_0^3Y$ in $x$
is respectively $1$ and $\zeta$. Translation preserves this
coefficient and cubing the constants gives signs $+1$ and $-1$.
In row A use the coefficient $\zeta$ of $X_0^3$, since higher
pole orders are absent. The sign is $-1$. These are the actions
on $M$ and hence on $E_m$ when it is nonzero. In this case
\eqref{eq:3} identifies $\cK_m$ with a group of order three
having the same return sign. Indeed the scalar condition on the
line is $c^3=\epsilon c$ in $k$, with solution space $\FF_3$ or
$\zeta\FF_3$. The upward maps are isomorphisms by
Theorem~\ref{thm:bound}, and reduction composed with an upward
map is multiplication by three, hence zero. The minimal periods
of nonzero classes are one and two for the positive and negative
signs, respectively.

Here is a generating word. Reduce $-\psi(s(u))$ modulo
Artin--Schreier differences to a sum of monomials $u^e$ with
$e>0$, $3\nmid e$. The representative is unique, since a nonzero
difference of this form cannot have pole order prime to three at
infinity. By equivariance and injectivity of the marking, cubing
the coefficients multiplies the representative by $\epsilon$.
It therefore equals $b(u)$ for sign $+1$ and $\zeta b(u)$ for
sign $-1$, with $0\ne b=\sum_e b_eu^e\in\FF_3[u]$. Put
$B=\sum_e [b_e][u]^e$ using Witt addition and $L_v=\dlog[v]$.
At depth $m$ take the word
\begin{equation}\tag{37}\label{eq:37}
 \alpha_j=3^{m-1}\epsilon^j B L_v\qquad(j\ge0).
\end{equation}
Here row $j$ represents tower level $j+1$. The phase formula
of \cite[Proposition~3.2]{Hao} at length one gives $cb$ with
$c\in\FF_3$ for the one-phase word and $(c-c^3)b$ with
$c\in\FF_9$ for the two-phase word. The latter values run through
$\zeta\FF_3 b$. Thus trace duality and the injective upward maps
give a generator at every depth. Changing the initial phase can
only change its sign.

The word $3^{m-1}\lambda$ is nonzero on the base at depth $m$.
Its shift exchanges the zero and nonzero rows, so cannot agree
with it or its negative on any tail. By the word injection
\cite[Lemma~3.1]{Hao} these statements hold in the full quotient.
It follows that $3^{m-1}\lambda$ lies outside the kernel in
every case, so the image of $\lambda$ in $T_m(C)$ has exact order
$3^m$. This proves the path assertion of Theorem~\ref{thm:elliptic}.

Throughout this argument $F$ is induced by inclusion of genuine
fixed points and $R_{\mathrm{cyc}}$ is cyclotomic restriction.
The path quotient of \cite[Proposition~2.1]{Hao} uses
$Q_m=W\Omega^1/V_{\mathrm{Witt}}^mW\Omega^1$, retaining the
$dV_{\mathrm{Witt}}^m$ terms. Its denominator is the image of
$1-F\sigma$ on the full product, with $\sigma$ the left shift.
Periodicity concerns the representative. The sequence exhibiting
its vanishing after pullback has no prescribed period.

\subsection{Polynomial models over the original ring}

In Examples A--E take the algebra defined by \eqref{eq:6} over
$\FF_3[u,v^{\pm1}]$. The equation in $Y$ is monic of degree nine
and its derivative is one, so each algebra is finite \'etale of
rank nine. The disjointness argument in Section~\ref{sec:elliptic}
gives geometric integrality of the generic curve and hence
connectedness. All five examples have $A_\times\in K^9$, and the
constant terms at both ends after normalization by the leading
coefficients are cubes. Indeed, if a constant local parameter at
$O$ gives $w=a_*z^{-9}+\cdots+a_0+O(z)$, the other summand of
$\mu v+\nu/v$ has positive order at either pole. Thus the normalized
constant terms of $1/v$ at $P$ and $v$ at $Q$ are both
$(a_0-t)/a_*$. Write $s=u^9$ in these examples, specifying the
parameter of row A separately when it differs from $s$.

\paragraph{Example A. Negative return in row A.}
Take $t=0$, $\mu=u^{78}$ and $\nu=u^3$. The parameter in row A
is $u^{81}$. We have $[\psi]=[\zeta u]\ne0$ and both coefficients
are cubes. Every kernel has order three with negative return.
Its generator at depth $m$ is given by \eqref{eq:37} with $b=-u$.

\paragraph{Example B. Positive return.}
Take $t=-s^{27}-s^9$, $\mu=1$ and $\nu=L_B(s)$. Both coefficients
are cubes, and the genus-$27$ calculation gives $[\psi]\ne0$.
The kernel has order three at every depth with positive return.

\paragraph{Example C. Negative return in row C.}
Take $t=s^3$, $\mu=1$ and $\nu=L_C(s)$. The Artin--Schreier
curve has genus nine. Again all kernels have order three, now
with negative return.

\paragraph{Example D. A vertical obstruction.}
Take $t=0$, $\mu=u^8$ and $\nu=u$. Here
$[\psi]=[\zeta u^9]=[\zeta u]\ne0$. The marking becomes trivial
on the generic covering curve. The nine components
at $u=0$ obstruct triviality on $U$, and all the kernels on the
surface are zero. We compute the orders of $F^+$ below.

\paragraph{Example E. A Picard boundary.}
Take $t=0$, $\mu=1$ and $\nu=s^3+s$, so the parameter in row A
is $s^3+s$. Since
$(-\zeta s)^3-(-\zeta s)=\zeta(s^3+s)$, the character vanishes.
Equation~\eqref{eq:36} gives $\Pic(U)[3^\infty]\simeq\Z/3$ and the
kernels vanish at all depths.

\subsection{Orders and a common correction in Example D}

Take the branch of $o^3-o=\zeta u^9$ with residue zero at $u=0$.
The nine components correspond to the roots of
$p_9(y)=y^9-y^6+y^3+y$. At a root $y$, one has
$X_0=y^3-y^2-y$ on the fibre. Substituting in the row A formula
$\mathcal A=\zeta(X_0+Y-X_0Y+X_0^3)$ gives
\[
 h_y=\bar x_y=\zeta(-y^4-y),\qquad
 a_y=(\partial\mathcal A)_y=\zeta(1-y-y^3).
\]
Put $Z(y)=-y^4-y$ and $A(y)=1-y-y^3$. The identity
$Z^3+Z=-(y^3+1)p_9(y)$ gives $h_y^3=h_y$. Among the nine roots
only $y=0$ gives $h_y=0$, since $p_9(-1)\ne0$. Cubing permutes
the roots and $h_{y^3}=-h_y$, so each nonzero value occurs four
times.

Holding $v$ fixed we have $w=u/v+O(u^8)$, $R=-w+O(u^8)$ and
$o=O(u^9)$. Since $\partial^2\mathcal A=\zeta$, we get
$x=h_y+a_yw-\zeta w^2+O(u^3)$ and
$Dx=-a_yw-\zeta w^2+O(u^3)$. Consequently
\[
 F^+=1-h_y^2+(h_y-1)a_yw+
         \bigl(-(h_y+1)\zeta-a_y^2\bigr)w^2+O(u^3).
\]
For $h_y=-1$ the linear coefficient is nonzero, and for $h_y=1$
the quadratic coefficient is $A(y)^2-Z(y)\ne0$. To check both
assertions directly, in $\FF_3[y]/(p_9)$ the inverses are
\[
 \begin{aligned}
 A^{-1}&=-y^8-y^7+y^5-y+1,\\
 (A^2-Z)^{-1}&=y^8-y^6-y^4-y^3-y^2+1 .
 \end{aligned}
\]
Thus the actual orders of $F^+$ on the groups $h_y=0,-1,1$ are
$0,1,2$, respectively. With first root $0$ the eight ordered
differences give four each of $1$ and $2$ modulo three. Among all
$72$ ordered distinct pairs each residue occurs $24$ times. Taking
the inverse interchanges the two nonzero residues.

For the generic assertion, \eqref{eq:34} uses $V_0=v/u$. Passing
to $v$ changes the compensating cocycle by a cocycle of constants
in $K'^\times/K'^{\times3}$. For $G'=\Gal(K'/K)$ we have
\[
 H^1(G',K'^\times/K'^{\times3})=0.
\]
Indeed, apply the exact sequence for cubing on $K'^\times$,
Hilbert~90 and $H^2(G',K'^\times)\subseteq\Br(K)=0$ by Tsen's
theorem. Hence a single constant factor corrects the compensation
on the generic curve. It changes the orders by the same amount
on a whole fibre over a fixed branch, so all the differences just
computed persist. After the parameter change $u=z^3$, both factors
$z^{24},z^3$ are cubes and $[\zeta z^{27}]=[-\zeta z]\ne0$.
The new kernel has order three and the image of the old kernel is
zero.

\subsection{A model with a finite pole}

\paragraph{Example F. Normalization at the pole.}
Set
\[
 t_0=-u^{-18}+u^{-12}+u^{-6}+u^2-u^6,\qquad
 t=t_0^9,\qquad \mu=\nu=u^{90}.
\]
Take the normalization of $\FF_3[u,v^{\pm1}]$ in the function
field of \eqref{eq:6}. It is finite by excellence and finite
\'etale away from $u=0$. Section~\ref{sec:elliptic} gives the
generic group and inertia. Here $A_\times$ and both normalized
constant terms are ninth powers. The pole order $p=162$ and the
two orders $90$ satisfy \eqref{eq:P1}. To establish the existence
of the required \'etale model we check the normalization locally.

At $O$ on $B$ take $z=X_0/Y$ and put $Y=z^{-3}A$. Then
$A^2-A=z^4$, $A(0)=1$, whence
\[
 Y=z^{-3}+z+O(z^5),\qquad
 w=-z^{-9}+z^{-6}+z^{-3}+z-z^3+O(z^5).
\]
Substitute $z=u^{18}$ in this series for $w$ and call its value
$w_*$. The displayed terms agree with $t$ through orders less
than $90$. The local closure of the elliptic cover at infinity
is a tame quadratic extension of the first-sheet field $k((z))$,
because inertia has order eighteen and the first sheet has local
degree nine. This quadratic field is $k((z^{1/2}))$ since $k$ is
algebraically closed. It is contained in $k((u))$ under our
substitution. Thus all nine roots $Y_i$ of
$p_9(Y)=w_*-w_*^3$ belong to $k((u))$ and have pole order $54$.

If $\Delta$ is the difference of two distinct roots, then
\[
 \Delta^9-\Delta^6+(1+Y_i^3)\Delta^3+\Delta=0 .
\]
For $\ord_u\Delta>81$ the last term would have strictly smallest
order. Hence $\ord_u\Delta\le81$. Now use the required
$w=t+u^{90}(v+v^{-1})$ and write $Y=Y_i+u^{90}Z$. After division
by $u^{90}$ the equation becomes
\[
 u^{720}Z^9-u^{450}Z^6+u^{180}(1+Y_i^3)Z^3+Z
       =\frac{(w-w^3)-(w_*-w_*^3)}{u^{90}} .
\]
All coefficients lie in $k(v)[[u]]$. In particular the coefficient
of $Z^3$ has order $180-162=18$. The reduction is monic linear,
so Hensel's lemma gives one root near each $Y_i$, distinct by
the bound $81$. The extension therefore splits completely over
$k(v)((u))$.

Extension of constants to $k$ preserves normality, and completion
of the normalization at the height-one point commutes with
normalization by excellence. The splitting proves \'etaleness at
that point. Purity of the branch locus over the regular base and
faithfully flat descent now give a finite \'etale algebra over the
whole original ring. The fibre over $u=0$ has nine components of
degree one over $\Gm$ after extension of constants. By
Section~\ref{sec:poles} all base-change kernels vanish.

\section{A common pair of groups at all depths}\label{sec:general}

We now drop the dimension condition and work throughout with
\textup{(D0)}. Return to the notation of Section~\ref{sec:cocycles}.
In particular $W$ again denotes the complete curve of ordered
pairs of distinct sheets. We determine exactly which elements
of $M$ arise from cocycles and which of them arise from boundaries.

\subsection{The difference correspondence and the vertical orders}
On divisor classes let $\Delta=p_2^*-p_1^*:J\to J_W$.
The two pullbacks of $9P$ are equal as divisors, since both are
the fibre of $v$ over zero. The divisor group is torsion free,
so the pullbacks of $P$ agree. The same holds for $Q$. Hence
there is a map on geometric three-primary torsion
\[
 \Theta:J'(\Omega)[3^\infty]\longrightarrow J_W(\Omega)[3^\infty],
 \qquad \Theta(\pi[A])=[\Delta A].
\]
It is injective. In fact, for $q\pi[A]=0$ take a rational
function $g$ over $\Omega$ with
$\divi(g)=qA+b(P-Q)$ for some $b\in\Z$. If $\Delta A$ is
principal, $\delta g$ is a $q$th power since its divisor is
$q\Delta A$ and the constants are algebraically closed.
The section defined by $g$ on the open curve then descends to
$\mathbb G_{m,\Omega}$, where every section comes from a unit. Thus
$\pi[A]=0$.

Let $x\in J_W(K)[3^\infty]$ and choose $q$ killing $x$.
Since $\Br(K)=0$ by Tsen's theorem, $x$ is represented by a
degree-zero divisor $D$ over $K$. Choose $F\in K(W)^\times$
with $\divi_W(F)=qD$. Regard $F$ as a function on $V$ and set
\begin{equation}\tag{38}\label{eq:38}
 \beta_W(x)=
 \left[\left(\frac{\ord_Z F}{q}\bmod\Z\right)_{Z\subset V_c}
                 \right]_{c\in k}.
\end{equation}
Here $Z$ indexes the prime components of the actual fibre $V_c$.
For each $c$ the target is a product of copies of
$\Q_3/\Z_3$, one per component, modulo the diagonal subgroup.
We identify fractions of three-power denominator modulo integers
with elements of $\Q_3/\Z_3$. Only finitely many fibres contribute.
Changing $D$ adds integral orders, and changing $F$ by a factor
in $K^\times$ adds a common value along each fibre, since all
multiplicities are one. Replacing $q$ by $3q$ permits the choice
$F^3$. Thus \eqref{eq:38} is a well-defined homomorphism. It
requires an actual $K$-point, a stronger requirement than
invariance of a geometric point over an imperfect field.

\subsection{Cocycles over the original field}
Inside $M$ define
\begin{equation}\tag{39}\label{eq:39}
 \begin{aligned}
 A_*&=\{T\in M:\ \Theta T\in J_W(K),\ \beta_W(\Theta T)=0\},\\
 B_*&=A_*\cap\pi J(K).
 \end{aligned}
\end{equation}
\begin{mainthm}[Groups independent of depth]\label{thm:fixed}
For every $m\ge1$ the injection in \eqref{eq:4} identifies
\begin{equation}\tag{40}\label{eq:40}
 \begin{gathered}
 C_m^1=A_*[q],\qquad \Pic(U)[q]=B_*[q],\\
 E_m=A_*[q]/B_*[q],\qquad E_\infty=A_*/B_* .
 \end{gathered}
\end{equation}
All identifications respect $\tau$ and the upward maps. The
first stable depth is the least positive $m$ such that
$3^m A_*=3^m B_*$.
\end{mainthm}

\begin{proof}
\proofpart{Necessity on the curve of pairs}
Interchanging the two sheets fixes each geometric point of $W$
above either end. Indeed these points correspond to inertia orbits
of ordered distinct pairs. In labels $\Z/9$ for a regular cyclic
subgroup, the reflection $x\mapsto i+j-x$ interchanges $i,j$.
For an actual cocycle represented by $F$, the product
$F_{12}F_{21}$ is a $q$th power. At each end twice the order is
therefore divisible by the odd number $q$. On the open curve the
divisibility follows from the section condition. Thus $D=\divi_W(F)/q$
is defined over $K$. Over $\Omega$, write the cocycle as
$\delta g$ modulo $q$th powers as in Theorem~\ref{thm:bound}.
A degree-zero extension $A$ of the open divisor $\divi(g)/q$
satisfies $\divi(g)=qA+b(P-Q)$. It follows that $[D]=\Theta T$,
where $T=\pi[A]$. The section on $V$ gives $\beta_W([D])=0$.

\proofpart{Recovery of the cocycle}
Conversely take $T=\pi[A]\in A_*[q]$, using a geometric
degree-zero divisor $A$. Represent $\Theta T$ over $K$ by $D,F$
as above, with the given $q$. Geometrically $D-\Delta A$ is
principal, so $F$ equals $\delta g$ times a $q$th power for a
choice of $g$ as above. The interchange product and the function
$F_{12}F_{23}/F_{13}$ on the all-distinct triple curve are
geometrically $q$th powers. Their divisors over $K$ are multiples
of $q$, being sums of pullbacks of $qD$. After division by $q$
these divisors are geometrically principal. By the degree-zero
descent argument in Section~\ref{sec:cocycles}, each function
is a constant in $K^\times$ times a $q$th power over $K$.

Let $c_2$ be the constant for the interchange product.
Multiplication of $F$ by $c_2^{(q-1)/2}$ makes that product a
$q$th power. Now transposing the first and third sheets preserves
the all-distinct component and fixes the remaining constant class
but takes the triple ratio to its inverse modulo powers. Since
$q$ is odd the class is trivial. Taking one on the diagonal
handles the triple intersections with repeated entries.

For each $c$, vanishing in \eqref{eq:38} gives a common residue of
the orders of this adjusted $F$ modulo $q$ on $V_c$. Interchange
takes that common residue to its negative, so it is zero.
Horizontal orders are already divisible by $q$. We have produced
a section on all of $V$, and the triple identities in the function
fields give the identities of sections by regularity. Its image
in $M$ is still $T$. This proves the first equality of
\eqref{eq:40}.

\proofpart{Recovery of a single boundary}
A section on $U$ gives a divisor class on the generic open curve
defined over $K$, hence a point of $\pi J(K)$ since $P$ is rational.
Conversely let $T\in A_*[q]\cap\pi J(K)$. We may choose $A$ over
$K$ and $g\in K(\YY)^\times$ with $\divi(g)=qA+b(P-Q)$.
Use $\delta g$ itself as $F$. Its interchange product is one, so
the preceding argument applies directly to its vertical orders.

For two different components of $U_c$, their function fields are
finite separable extensions of $k(v)$. Their tensor product over
$k(v)$ is a nonzero finite \'etale algebra. Each field factor gives
a component of $V_c$ over this pair. Both projections have
multiplicity one there. The divisibility of the corresponding
order of $\delta g$ makes the two orders of $g$ congruent modulo
$q$. This gives a common residue on every fibre, including a fibre
with just one component. Take integer lifts $r_c$ of these residues
with finite support. Multiplying $g$ by
\[
                         \prod_{c\in k}(u-c)^{-r_c}
\]
produces a section on $U$ without changing its boundary. This proves
the second equality of \eqref{eq:40}. The others follow from
\eqref{eq:4} and filtered union.

\proofpart{The stable depth}
The group $A_*[3]$ is finite. Put
$D_\infty=\bigcap_{j\ge0}3^j A_*$. For $x\in D_\infty$ the set
of its division points by three is nonempty and finite. Its
intersections with $3^j A_*$ are nested and nonempty since
$x\in 3^{j+1}A_*$. Thus $D_\infty$ is three-divisible.
The descending sequence $A_*[3]\cap 3^j A_*$ eventually equals
$D_\infty[3]$. For such $j$ we have $3^j A_*=D_\infty$.
Indeed if $y\in3^j A_*$ is killed by $3^r$, choose in $D_\infty$
a $3^{r-1}$-division point of $3^{r-1}y$ and subtract it from $y$.
Induction on $r$ gives the assertion. In particular
$A_*/D_\infty$ is a quotient of the finite group $A_*[3^j]$,
by divisibility of $D_\infty$.

Transfer and \eqref{eq:40} give $9A_*\subseteq B_*$, whence
$D_\infty\subseteq B_*$. Put $\bar A=A_*/D_\infty$,
$\bar B=B_*/D_\infty$. Three-divisibility gives
\begin{equation}\tag{41}\label{eq:41}
 E_m\simeq \bar A[3^m]/\bar B[3^m],\qquad
 E_m=E_\infty\ \Longleftrightarrow\ 3^m\bar A=3^m\bar B .
\end{equation}
Indeed surjectivity is the equality
$\bar A=\bar A[3^m]+\bar B$. Since $3^m D_\infty=D_\infty$,
this gives the claimed criterion for the original groups.
The same depth works for $\cK_m$ by faithful scalar descent in
\eqref{eq:3}.
\end{proof}

For the nonconstant elliptic case \eqref{eq:21} gives $3A_*=0$.
In general the exponent bound by itself does not give stabilization
at depth two. For instance the abstract groups $A'=\Z/27$,
$B'=9A'$ give successive orders $1,3,9$ for $A'[3^m]/B'[3^m]$.
This example concerns the group calculation alone.

\section{Parameter change and the marked subgroup}\label{sec:parameter}
\subsection{The character of an invariant class}
Retain \textup{(D0)}. For $T=\pi R\in M$ define its fractional
character by
\begin{equation}\tag{42}\label{eq:42}
 \sigma R-R=-n_\sigma D_0,\qquad
 \chi(T)(\sigma)=n_\sigma/9\bmod\Z\qquad(\sigma\in\Gamma).
\end{equation}
The difference is in the constant group $\langle D_0\rangle$.
This defines a continuous homomorphism independent of the lift
even if the field of definition of $R$ is inseparable. We have
$\chi(\pi J(K))=0$ on three-primary torsion. For the same lift as
in Section~\ref{sec:witt}, the exponent $j_\sigma$ of $v$ in
$\sigma F/F$ modulo ninth powers is $-n_\sigma\bmod9$.
We use the convention $1-\varphi$ for the Artin--Schreier--Witt
connecting map throughout.

Set $K_d=k(z_d)$ with $z_d^{3^d}=u$ and $d\ge0$.
Denote the successive base changes on the parameter line by
$f_d$, given by $z_d=z_{d+1}^3$ and fixing $v$.
We use subscripts $d$ for the resulting $X_d,U_d,E_{m,d}$ and
$A_{*,d},B_{*,d}$. The subscript zero denotes the original
objects. The changes are universal homeomorphisms. In particular
we may identify the character groups of the affine parameter
lines and use the same $\Gamma,M$ throughout. The separable
projection, groups and geometric jumps persist under these
purely inseparable extensions.

For a character $\chi$ of the affine line of order dividing $q$,
let $\markv(\chi)$ be the class with connecting cocycle
$[v^{q\chi(\sigma)}]$, with exponents read modulo $q$.
Equivalently it is represented by the marked Witt word of
\cite[\S3]{Hao}. Denote by $H_{m,d}^{\circ}$ the group of
these characters whose classes vanish on the whole of $U_d$.
We view it as a subgroup of $E_{m,d}$ via the marked injection.

\begin{mainthm}[Two maps on the kernels]\label{thm:parameter}
With the character identifications just given,
\begin{equation}\tag{43}\label{eq:43}
 \begin{aligned}
 f_d^*(E_{m,d})&=\chi(A_{*,d}[3^m])\subseteq H^\circ_{m,d+1},\\
 r(E_{m,d})&=3\chi(A_{*,d}[3^m])\subseteq H^\circ_{m-1,d}
                                      &&(m\ge2).
 \end{aligned}
\end{equation}
The kernel of $f_d^*$ on $E_{m,d}$ is killed by three and two
successive reductions are zero. Parameter change preserves exact
order nine. The original stable kernel has an element of order nine
if and only if $\chi(A_*)$ contains a character of order nine.
\end{mainthm}

The proof depends on an infinitesimal property of the difference
correspondence. It applies without a condition on $A_\times$.

\subsection{The connected part of the difference kernel}
Write $\Delta$ as the composite
$J\xrightarrow{\pi} J'\xrightarrow{\beta} B_\Delta
\hookrightarrow J_W$, where $B_\Delta$ is its image.

\begin{lemma}\label{lem:frobenius}
As group schemes over $K$ we have
\begin{equation}\tag{44}\label{eq:44}
                 \ker\beta\subseteq\ker(F_{J'/K}),
\end{equation}
where $F_{J'/K}$ is relative Frobenius.
\end{lemma}

\begin{proof}
Work over $\Omega$. On the Jacobian the sum of the nine sheets
factors through the Jacobian of the projective line and is zero.
Thus $p_{1*}p_2^*=[-1]$, and $p_{1*}\Delta=[-9]$ because
$p_1$ has degree eight. Hence $\ker\Delta$ is finite and killed by
nine. The injectivity of $\Theta$ gives
$\ker\Delta(\Omega)=\langle D_0\rangle$, so $\ker\beta$ is
connected. As $\pi$ is \'etale, it suffices to study the formal
kernel of $\Delta$ at zero.

\proofpart{Fixed principal parts}
Let $\xi:Z\to\YY$ and $\vartheta:Z\to W$ be the maps from
the normal closure curve, of degrees $56$ and seven. Take a
point stabilizer $B_0$ and a regular cyclic subgroup
$S=\langle s\rangle$ of order nine. Choose labels so that,
using inverse pullback for a left action,
$\vartheta^*\Delta=(s-1)\xi^*$. Pullback followed by trace is
multiplication by the respective degree, invertible on the formal
groups. The $B_0$-invariants in the formal Jacobian of $Z$ are
the image under $\xi^*$, by the trace formula and division by
$56$. Since $B_0S=G$, this identifies the formal kernel with
the $G$-invariants in the formal Jacobian of $Z$.

For a local Artin $\Omega$-algebra with residue field $\Omega$
and maximal ideal $\mathfrak m$ put
$V(L)=1+\mathfrak m\otimes_\Omega L$ for an $\Omega$-algebra $L$.
The exact sequence of principal units on the curve expresses
the formal Picard group as the sum of local principal parts
$V(L_x)/V(\cO_{L_x})$ modulo the image of $V(\Omega(Z))$,
where $L_x$ is the completed local field. The kernel of this
last map to principal parts is $V(\Omega)$. These descriptions
also follow by filtering in powers of $\mathfrak m$ and using
the additive principal-parts sequence on each graded piece.

The groups $H^1(G,V(\Omega))$ and $H^2(G,V(\Omega))$ vanish.
For additive graded pieces the first vanishes by simplicity
of $G$. In degree two restriction to the Sylow subgroup $S$
is injective by transfer, since its index is $56$. Inversion
by a reflection acts as $-1$ on
$H^2(S,\Omega)=\Omega/9\Omega$, so the invariant image is zero.
The normal basis theorem gives $H^1(G,V(\Omega(Z)))=0$
by the same filtration. The long exact sequences therefore
show that invariant classes lift to invariant principal parts
and that the invariant relations come from rational principal
units on the base. Since the formal Picard group of $\PP^1$
is zero, these relations remove the local base parts independently.
The unramified points contribute nothing. The resulting functor
is the product over the two ends of
\[
 \big(V(L)/V(\cO_L)\big)^I
 \big/\operatorname{im}\big(V(L^I)/V(\cO_{L^I})\big),
\]
where $L$ is now the completed closure field at one point and $I$
its inertia group. Each factor is represented by a finite local
group scheme, since it is the fixed subfunctor of an idempotent
projection of the finite formal kernel.

\proofpart{Tangent dimension}
At either end write $L=\Omega((z))$ and choose a uniformizer
negated by a reflection, using its anti-invariant part. Choose
$s$ to generate the local wild subgroup. The orders of
$s(z)/z-1$ and $s^3(z)/z-1$ are one and seven.
An invariant additive principal part has an even representative
by averaging. Subtracting elements of the base field removes
leading poles of order divisible by eighteen. For a nonzero class
take the resulting leading pole order $n$. If $3\nmid n$ then
$s-1$ produces an uncancellable pole of order $n-1$.
Otherwise $3\parallel n$ since $n$ is even and $18\nmid n$.
The top term then produces a pole of order $n-3$, which requires
a nonzero term of order $n-2$ for cancellation. These assertions
follow by expanding $s(z)^{-n}$, cubing the expansion for $n/3$
in the second case.

If $n\ge12$, the term of order $n-2$ produces under $s^3-1$
a unique pole of order $n-9$, since the top term reaches at
most $n-21$ and the lower terms have smaller orders. This is
impossible. Thus $n=6$ is the only possibility. Subtracting a
multiple to cancel that pole proves that the tangent dimension
is at most one. A nonzero tangent vector may be represented by
\[
                  p=z^{-6}+b z^{-4}+c z^{-2},\qquad b\ne0 .
\]

\proofpart{Obstruction to extension through degree three}
Suppose this vector lifts over $\Omega[\varepsilon]/(\varepsilon^4)$.
Take an even representative by averaging under the reflection
in the principal-unit group, where squaring is invertible.
Using the truncated logarithm through degree two and subtracting
integral and base parts successively, write it as
\[
 1+\varepsilon p+\varepsilon^2(p^2/2+q_*)+\varepsilon^3 h,
                 \qquad q_*\in\Omega p .
\]
Indeed the second logarithm coefficient is an invariant additive
principal part, so the tangent calculation applies again. For
$g=s,s^3$ write $e_g=(g-1)p$. Comparing coefficients in the
quotient of the transformed unit by the unit gives the necessary
condition
\[
 (g-1)h\equiv (p^2/2+q_*)e_g+
       p\big(e_g^2/2+(g-1)q_*\big)\pmod{\cO_L}.
\]
The constant term of $e_s$ is zero. Conjugating $s$ to $s^{-1}$
by the reflection fixes this constant term and also sends it to
its negative. The order of $e_{s^3}$ is exactly three, from the
term $b z^{-4}$. Thus the two differences of $h$ have poles of
order at most eleven and exactly nine, respectively.

Remove leading terms of $h$ of order divisible by eighteen using
base principal parts. If there is no pole or its order is at most
twelve, the second difference has pole order at most five.
For $n>12$ prime to three the first has order $n-1>11$.
The remaining even orders satisfy $3\parallel n$ and $n\ge24$.
The term of order $n-2$ must again occur to cancel the first
difference at order $n-3$. It forces a unique pole in the second
difference of order $n-9>9$. This exhausts the possibilities.

A finite local algebra of tangent dimension one over $\Omega$
is $\Omega[T]/(T^e)$. If $e\ge4$, a nonzero tangent vector
would admit the excluded lift. Hence $e\le3$, and tangent
dimension zero gives just the residue field. Every element of
the augmentation ideal in the product of the two group schemes
has cube zero by additivity of cubing. Relative Frobenius thus
kills the connected kernel, and faithful flatness proves
\eqref{eq:44} over $K$.
\end{proof}

\subsection{Rational classes and the two transitions}
\begin{proof}[Proof of Theorem~\ref{thm:parameter}]
By Lemma~\ref{lem:frobenius}, relative Frobenius on $J'$ factors
through $\beta$. If $T\in A_{*,d}$, the point $\Theta T$ is
rational over $K_d$, so the Frobenius image of $T$ on the twist
is rational over $K_d$. Taking cube roots of the coordinates gives
$T\in J'(K_{d+1})$, since $K_d^{1/3}=K_{d+1}$. Composing instead
with Verschiebung gives $3T\in J'(K_d)$.

\proofpart{Recognition of a marked class}
Let $T\in A_{*,d}[q]$ represent $e\in E_{m,d}$.
We claim that $e$ is marked precisely when $T\in J'(K_d)$.
This property of a representative is unchanged on adding an
element of $B_{*,d}[q]$. If $e$ is marked, it dies on passing to
the separable closure of the parameter field on the generic
curve. Its cocycle on ordered sheets is then a boundary over
that separable closure. Taking the divisor of the trivializing
section and dividing by $q$ gives a representative of $T$ on
the open curve over the separable closure. Since $T$ is fixed
by $\Gamma$, it is rational.

Conversely, a rational $T$ has a separable lift $R$ through the
finite \'etale isogeny $\pi$. Take the cyclic splitting field of
$\chi(T)$, over which $R$ is rational. Represent $R$ by a divisor
$A$ there and take $\divi(g)=qA+b(P-Q)$, possible because
$qR\in\langle D_0\rangle$. In particular $q\chi(T)=0$ as a
fractional character. As in \cite[Theorem~B and \S4.1]{Hao},
after one rescaling by a constant we obtain
\[
 \frac{\sigma g}{g}\equiv v^{-q\chi(T)(\sigma)}
                                  \pmod{(\,\cdot\,)^q}.
\]
Here the exponent uses a rational representative of the character,
read modulo $q$. Indeed \eqref{eq:42} gives this formula up to
constant factors. The factors form a cocycle in the multiplicative
group of the splitting field modulo $q$th powers. Its first
cohomology vanishes by Hilbert 90 and vanishing of the relative
Brauer group by Tsen's theorem. This gives the rescaling. The
displayed negative exponent cancels the positive connecting
cocycle for $1-\varphi$.

For completeness, if the character has order $b'>1$, choose a
generator with value $1/b'$ and write the equality with a factor
$h^q$. The norm gives $\Nm h=v$, by uniqueness of $q$th roots.
At a finite point of ramification the local branches over the
parameter line are isomorphic totally ramified extensions of
index divisible by three. Their Eisenstein equations stay
Eisenstein after completion at any component of the fibre on
$U_d$, since the parameter on the line still has order one there.
Multiplying norm preimages in a single branch gives a unit whose
norm is $v$. Reduction would make $v$ a cube in a finite separable
extension of $k(v)$, which is impossible. Thus $\chi(T)$ is
unramified on the affine line.

The generic cocycle of the resulting marked class is represented
over the splitting field by $\delta g$ and maps to $T$. The
injectivity argument of Section~\ref{sec:cocycles} also applies
on the generic open curve alone. The generic cocycles agree, so
the two base classes agree there. Finally
$H^1(X_d,\sL_m)=H^2(X_d,\Gm)[q]$ injects into the Brauer group
of the function field by regularity. This identifies $e$ with
$\markv(\chi(T))$ on the original open base, including the
simultaneous vertical condition.

\proofpart{Images}
Parameter change preserves the geometric divisor class $T$.
Reduction replaces the divisor divided by $q$ by the same divisor
divided by $q/3$, hence sends $T$ to $3T$. The two rationality
statements at the start of the proof and the recognition result
give \eqref{eq:43}. A second reduction gives the zero character
since $9\chi(T)=0$.

There is a map back on the bases with ring map
$z_{d+1}\mapsto z_d$, $v\mapsto v^3$ and cubing on constants.
The composite on the original ring is absolute Frobenius. On
the small \'etale site its action on the units is cubing under
the canonical identification, hence its action on the classes
is multiplication by three. In particular $\ker f_d^*$ is
killed by three. To see that exact order nine is preserved, suppose
the image of $e$ is killed by three. Then $3\chi(T)=0$, so
$r(e)=0$ by \eqref{eq:43} for $m\ge2$. Since reduction followed
by the upward map is multiplication by three, $3e=0$.
At $m=1$ the latter already holds. Conversely an image of order
nine forces order nine by transfer. Passing to the union and
using \eqref{eq:3}, which preserves exponents by faithful descent,
proves the asserted criterion.
\end{proof}

If the original kernel is nonzero at some depth, the noncube
vanishing theorem of \cite{Picard} implies $A_\times\in K^3$.
Consequently $A_\times\in K_1^9$ after one parameter change,
and the constant coefficients in the two Laurent expansions
normalized by their respective leading coefficients lie in
$K_1^3$. Equation~\eqref{eq:43} describes exactly the image
of the classes from the original base. To decide if a given
order-nine marked class on the new base comes from the old
one, its character must be tested against $\chi(A_*[3^m])$
at depth $m$, or against $\chi(A_*)$ in the union.

\subsection{A normal form for all depths}\label{sec:normal}
View all $E_m$ on the original base inside the same cohomological
Brauer group. Every $e\in E_\infty$ has a unique expression
\begin{equation}\tag{45}\label{eq:45}
 e=\markv(\chi)+\big[(a_-(u)/v+a_+(u)v)\,du\big],
 \qquad a_\pm\in k[u] .
\end{equation}
Here $\chi=\chi(T)$ comes from \eqref{eq:42} for a representative
in $A_*$. The brackets mean the image of a depth-one class under
the upward maps. Membership in the kernel is a condition on the
sum. In particular $3e$ is marked, but its vanishing after pullback
may use a higher depth.

Indeed the pullback of $e$ under $f_0$ equals the pullback of
$\markv(\chi)$ by \eqref{eq:43}. Their difference on the original
base is killed by three, by the absolute Frobenius argument on
the base, so it comes from depth one. The Cartier description
and Laurent normal form of \cite[Lemma~5.1]{Hao} represent such
a class uniquely by a finite sum of terms
\[
 b(u)\ell,\qquad a_j(u)v^j\,du\ (3\nmid j),\qquad
 b_j(u)v^j\ell\ (j\ne0,\ 3\mid j),
\]
where $\ell=d\log v$, the polynomial $b$ is supported on positive
exponents prime to three, $a_j\in k[u]$, and
$b_j\in u k[u^3]+u^2k[u^3]$.

After $u=z_1^3$ the middle terms vanish. Cartier on the first
term gives $b(z_1^3)^{1/3}\ell$, still in normal form. On the
last terms it gives $b_j(z_1^3)^{1/3}v^{j/3}\ell$. If $3\mid j/3$
this is in normal form. Otherwise subtract the differential of
$b_j(z_1^3)^{1/3}v^{j/3}/(j/3)$. For nonzero $b_j$ the remaining
$dz_1$ coefficient is nonzero, since the exponents of the new
coefficient are prime to three. The indices $j/3$ are distinct,
so a class killed by this pullback can contain only the middle
terms.

Take a finite separable extension of $K$ splitting $\chi$.
In the function field of the actual cover over this extension,
the sum $\eta$ of the middle terms has zero Brauer class. Hence
$\eta=Z-\cC Z$ for a closed rational form $Z$ by the Cartier
sequence. Only a field solution is needed. At either end take
a parameter $w_b$ and use the logarithmic basis $du,d\log w_b$.
The elements $u,w_b$ form a three-basis over cubes after the
separable extension. In this basis Cartier lowers a positive
pole bound to at most a third of that bound, rounded down,
as one sees by extracting the divisible exponents in the
Laurent expansion of the closed form. If the largest outward
exponent of $\eta$ at this end is $j\ge2$, the equation forces
the pole order of $Z$ to be at most $9j$. Since $du\wedge\ell$
has order ten in this basis, and the coefficient of the outer
term survives differentiation since $3\nmid j$, we obtain
\[
 9j-10=\operatorname{pole}(d\eta)
       =\operatorname{pole}(-d\cC Z)\le3j .
\]
Here exterior differentiation preserves the logarithmic pole
bound, and terms of different outward orders cannot cancel.
This is impossible for $j\ge2$. Applying the argument at both
ends leaves only the exponents $-1,1$. Parameter change determines
$\chi$ by injectivity of marked classes, and Laurent uniqueness
determines the two remaining coefficients. This proves
\eqref{eq:45}.

\subsection{The image after repeated parameter change}
Put $f=\dim_{\FF_3}J'[3](\Omega)$. At fixed depth $m$ we have
\begin{equation}\tag{46}\label{eq:46}
 \begin{aligned}
 A_{*,d}[3^m]&=M[3^m] &&\big(d\ge (21-f)m\big),\\
 E_{m,d}&=H_{m,d}^\circ=\chi(M[3^m]) &&\big(d\ge (21-f)m\big).
 \end{aligned}
\end{equation}
The second line uses the marked identification. A point of
$M[3^m]$ has purely inseparable residue field by invariance.
The finite group scheme $J'[3^m]$ has length $3^{20m}$ and
$3^{fm}$ geometric local pieces, all of the same length by
translation. Thus the degree of the residue field is at most
$3^{(20-f)m}$, since its geometric length is bounded by the
length of one piece. The point $T$ and its image $\Theta T$
are rational over $K_{(20-f)m}$.

Each further parameter change multiplies all the vertical orders
in \eqref{eq:38} by three. Indeed the universal homeomorphism
matches the components bijectively and
$z_d-c=(z_{d+1}-c^{1/3})^3$. Both parameters have multiplicity
one in their respective fibres by \'etaleness. After $m$ more steps
all the orders are divisible by $3^m$. Theorem~\ref{thm:fixed}
and rational recognition give \eqref{eq:46}.

To describe the images simultaneously, set
$D_M=\bigcap_{j\ge0}3^jM$. The argument for $D_\infty$ applies
since $M[3]$ is finite. Thus $D_M$ is three-divisible and $M/D_M$
is finite. Choose $a\ge1$ with $3^a(M/D_M)=0$. We have
$\chi(D_M)=0$ since the target is killed by nine, and every
coset has a representative in $M[3^a]$. It follows that
$\chi(M[3^m])=\chi(M)$ for $m\ge a$. For $d\ge(21-f)a$,
\eqref{eq:46} first handles $m\le a$. For $m>a$ the upward
maps preserve the characters already present at $a$ and
\eqref{eq:43} bounds the image by $\chi(M)$. Thus simultaneously
for every $m\ge1$,
\begin{equation}\tag{47}\label{eq:47}
 \begin{gathered}
 H_{m,d}^{\circ}=f_d^*E_{m,d}=\chi(M[3^m]),\\
 E_{m,d}=H_{m,d}^{\circ}\oplus\ker(f_d^*|_{E_{m,d}}).
 \end{gathered}
\end{equation}
The first equality identifies characters on neighbouring bases.
The marked subgroup maps isomorphically onto the image, giving
the splitting. By \eqref{eq:45} the last summand consists of
the two unmarked exponents and dies after one parameter change.
Its vanishing in \eqref{eq:46} is for each fixed $m$. Equation
\eqref{eq:47} gives a uniform statement about the image.
All maps commute with $\tau$, so \eqref{eq:3} transports these
statements to path kernels. Before scalar descent the direct
limit in both directions is $\chi(M)$.

In Example D one has $\chi(A_*)=0$ but $\chi(M)\ne0$.
After $u=z_1^3$ the two coefficients are cubes and the new
kernel has order three, while the old image is zero. In
Example E, $M\ne0$ but $\chi(M)=0$, and the three-torsion
already supplies a Picard boundary on the original surface.
For order nine over the original base, the relevant group
is $\chi(A_*)$. At depth $m$ the occurrence of such an element
is detected by $3\chi(A_*[3^m])\ne0$. It yields a nonzero marked
class one level lower. The stable depth on the original base
still requires \eqref{eq:41}.

\section{A test on the open surface and recovery of paths}\label{sec:paths}
\subsection{The three coordinates at a prescribed depth}
Set $j=\min(m,2)$ and $P_U=\Pic(U)$. For
$\chi\in H^1(\AAf^1_k,\Z/3^j)$ and $a_\pm\in k[u]$ form the
base class $c_j\in H^1(X,\sL_j)$ by \eqref{eq:45}, sending the
bracketed term up from depth one. We use $a\mapsto a/3^j$
for the character identification.

\begin{prop}\label{prop:triple}
At depth $m$ the elements of $E_m$ correspond bijectively to
the triples $(\chi,a_-,a_+)$ satisfying
\begin{equation}\tag{48}\label{eq:48}
 c_j|_U\ \in\
 \im\Big(P_U[3^{m-j}]\longrightarrow P_U/3^jP_U
                     \hookrightarrow H^1(U,\sL_j)\Big).
\end{equation}
Here $P_U[1]=0$. Addition is coordinatewise and $\tau$ acts
on the coefficients. In the union one can take $j=2$ and
replace $P_U[3^{m-j}]$ by $P_U[3^\infty]$.
\end{prop}

\begin{proof}
On the base the power sequence identifies $H^1(X,\sL_j)$
with the $3^j$-torsion of its cohomological Brauer group.
Transfer kills $E_m$ by nine, so the preimage at depth $j$
exists and is unique. Equation~\eqref{eq:45} gives the coordinates.
On $U$, the same sequence gives
\[
 0\longrightarrow P_U/3^jP_U\longrightarrow H^1(U,\sL_j)
          \longrightarrow H^2(U,\Gm)[3^j]\longrightarrow0 .
\]
The map to depth $m$ is inclusion on the right and multiplication
by $3^{m-j}$ on the left. Thus $c_j|_U$ must first have zero
Brauer image. For a representative $x\in P_U$ of the remaining
class, vanishing at depth $m$ is equivalent to
\[
 3^{m-j}x\in3^m P_U
 \quad\Longleftrightarrow\quad x\in3^jP_U+P_U[3^{m-j}].
\]
This proves both directions, and the union gives the last claim.
\end{proof}

The test applies to the total restriction of the three coordinates.
The individual summands need not vanish separately. An element
has exact order nine precisely when its character does. To test
a marked image from depth $m>2$ on the new base, use
\eqref{eq:48} there with $(\chi,0,0)$. Membership at depth two
requires the short restriction itself to be zero. Existence of
one character of order nine also leaves open simultaneous
realization of two prescribed independent inputs.

\subsection{Periodic representatives with all phases}
We give an explicit inverse to the description by triples.
In the complete de Rham--Witt complex write
\[
 Q_m=W\Omega^1/V^mW\Omega^1,\qquad L_v=d\log[v].
\]
We use the full product of paths modulo the image of
$1-F\sigma$, where $\sigma$ is the left shift, as in
\cite[\S\S2--3]{Hao}. Fix a period $r$ and a triple satisfying
\eqref{eq:48} and fixed by $\tau^r$. In the convention
$1-\varphi$ and with $1/3^m$ as generator, write the character
in standard Witt form $\sum_e b_e[u]^e$, where $e$ ranges over
positive integers prime to three. Only finitely many terms occur.
If $m>2$ then $3^{m-2}$ divides each $b_e$. Choose a normal basis
generator $\theta$ of $W_m(\FF_{3^r})$ over $\Z/3^m$, for instance
a lift of a normal basis generator of the residue field. Expand
\[
 \begin{aligned}
 b_e&=\sum_{i=0}^{r-1} b_{i,e}\varphi^{-i}\theta,
        & b_{i,e}&\in\Z/3^m,\\
 a_\pm&=\sum_{i=0}^{r-1}a_{i,\pm}(u)\,
           \overline{\varphi^{-i}\theta},
        & a_{i,\pm}&\in\FF_3[u].
 \end{aligned}
\]
The bar denotes reduction modulo three. With phases starting at
$i=0$, form a periodic sequence in $Q_m$ with entries given by
\begin{equation}\tag{49}\label{eq:49}
 \alpha_i=\sum_e b_{i,e}[u]^e L_v+
     3^{m-1}\big([a_{i,-}][v]^{-1}+[a_{i,+}][v]\big)d[u] .
\end{equation}
For the second term the ordinary first coordinate suffices in the
constant-path cohomology class. Indeed the tail from $dV$ at
depth one dies in the constant quotient by $1-F$
\cite[\S5.1]{Hao}. The upward maps given by multiplication by
three commute with $1-F$ and on logarithmic classes correspond
to cubing. Thus the tail still dies after passing up in that
quotient. The path calculation itself retains the full $Q_m$.

To verify every phase, multiply entry $i$ by $\varphi^{-i}c$
and then add the $r$ translates. The resulting constant path
for $c=\theta$ has exactly the triple of \eqref{eq:48}. For the
Frobenius conjugates of $\theta$ it has the corresponding
$\tau$-conjugate triples. Hence all $c$ pass the test. The trace
pairing over the unramified Witt extension is perfect. In
particular the matrix of conjugates of a normal basis is
invertible over that extension, as follows already by reduction
modulo three. Trace duality therefore recovers each individual
phase without division by $r$.

Conversely, by \cite[Theorem~A]{Hao} a kernel class fixed by
$\rho^r$ admits a periodic representative of period dividing $r$.
Applying the same sum to that representative with $c=\theta$
gives a constant class whose triple is determined by
\eqref{eq:45}. Formula~\eqref{eq:49} recovers the class because
all conjugate sums agree, by the trace-dual inversion in
\cite[\S3]{Hao}. Changing the phase acts by the return,
corresponding to $\tau$ on the triple. This constructs the
original path classes using the full denominator on the cover.

\paragraph{Scope of the classification.}
The group and character tests apply throughout \textup{(D0)}.
The explicit numerical classification in \eqref{eq:2} uses
$l(3P+3Q)\ge3$. For $l(3P+3Q)=1,2$ with $A_\times$ a cube,
a numerical classification on the original base, realization
of exact order nine there, and a uniform numerical bound on
the stable depth remain open.

\newpage
\phantomsection
\section*{Computational checks}
\addcontentsline{toc}{section}{Computational checks}
The directory \texttt{anc/} contains the programs, seven reference logs
and the coefficient certificate \texttt{certificate.json}. From the
directory containing \texttt{main.tex}, run
\begin{center}
\texttt{python3 -IB anc/replay.py -{}-strict}
\end{center}
The reference run used Python 3.12.14 and SymPy 1.14.0. This command
compares each log and the regenerated certificate byte for byte.
Messages about detected errors refer to deliberately altered inputs.
\begin{itemize}
\item \texttt{first\_equations.py} checks the Cartier columns, the
thirty row identities and the elimination in the two charts.
\item \texttt{regions.py} checks the ordered-pair equations, polar
coefficients and the local calculation for Example~F.
\item \texttt{reduce\_witt.py} uses \texttt{witt.py} to compute the
Witt reductions. \texttt{independent.py} checks the Taylor expansions,
pole subtractions and changes of coordinates.
\item \texttt{true\_examples.py} checks the arithmetic of the examples.
\texttt{tower.py} checks the permutation action, the local obstruction
and finite instances of the phase calculations.
\item \texttt{crosscheck.py} independently recomputes the first
equations and selected coefficient and pole calculations.
\end{itemize}
The programs check finite calculations. The proofs of the geometric
and cohomological statements and the arguments for all depths are
given in the text.

\phantomsection
\section*{Author contributions, AI assistance and review}
\addcontentsline{toc}{section}{Author contributions, AI assistance and review}
Rui Hao directed the study of base-change kernels in characteristic three, extending the analysis to degree-nine covers without a restriction on the product of the leading coefficients.

OpenAI's ChatGPT and Codex assisted with developing and checking the arguments, carrying out symbolic and finite-field calculations, preparing the verification programs, drafting and typesetting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version and the accompanying verification files. The internal checks do not constitute external peer review. This manuscript makes no claim of priority.

\phantomsection


\begin{thebibliography}{9}
\addcontentsline{toc}{section}{References}
\bibitem{GS}
P. Gille and T. Szamuely, \emph{Central Simple Algebras and Galois
Cohomology}, 2nd ed., Cambridge University Press, 2017.
\bibitem{Hao}
R. Hao, \emph{Cartier Bounds for Base-Change Kernels in THH
Fixed-Point Towers}, Hexagon Math,
\href{https://hexagonmath.org/abs/2612.10817v1}{2612.10817v1}.
\bibitem{Picard}
R. Hao, \emph{Picard divisibility and vanishing of base-change
kernels for degree-nine covers in characteristic three}, Hexagon Math,
\href{https://hexagonmath.org/abs/2612.10838v1}{2612.10838v1}.
\bibitem{Hart}
R. Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in
Mathematics \textbf{52}, Springer, 1977.
\bibitem{Serre}
J.-P. Serre, \emph{Local Fields}, Graduate Texts in Mathematics
\textbf{67}, Springer, 1979.
\end{thebibliography}
\end{document}